\documentclass[a4paper,11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=31mm,top=28mm,bottom=29mm,headheight=22pt,headsep=13pt,footskip=23pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage[scaled=.96]{inconsolata}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{tikz}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage{hyperref}
\definecolor{Ink}{HTML}{152F43}
\definecolor{Link}{HTML}{15576A}
\definecolor{Blue}{HTML}{235B86}
\definecolor{Rust}{HTML}{B04726}
\definecolor{Teal}{HTML}{117469}
\definecolor{Slate}{HTML}{47616E}
\definecolor{Pale}{HTML}{DCE5E9}
\hypersetup{colorlinks=true,linkcolor=Link,citecolor=Link,urlcolor=Link,
  pdftitle={Local configurations and a Lean proof of nonexistence for perfect Steiner triple systems of order 19},
  pdfauthor={Weilin Qi},
  pdfsubject={Combinatorial designs, exact enumeration and kernel-checked finite search},
  pdfkeywords={Steiner triple system, Lean 4, Hamilton cycle, proof certificate}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}\,{\small\nolinkurl{#1}}}}
\providecommand{\eprint}[1]{\url{#1}}
\setlist{nosep,leftmargin=1.6em,topsep=4pt}
\allowdisplaybreaks[1]
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Pale}\leaders\hrule height \headrulewidth\hfill}}
\renewcommand{\sectionmark}[1]{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\lean}[1]{\textup{\texttt{\detokenize{#1}}}}
\newcommand{\STS}{\operatorname{STS}}
\newcommand{\mc}[1]{\mathcal{#1}}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\pr}{\mathbb P}
\newcommand{\Ex}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\sech}{\operatorname{sech}}

\title{Local configurations and a Lean proof of nonexistence for perfect Steiner triple systems of order 19}
\author{Weilin Qi}
\date{31 December 2026}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{21.6}{24.8}\selectfont\bfseries
Local configurations and a Lean proof of\\
nonexistence for perfect Steiner triple\\
systems of order 19\par}
\vspace{12pt}
{\large Weilin Qi\par}
\vspace{3pt}
{\small\href{https://orcid.org/0009-0009-6580-5938}{ORCID 0009-0009-6580-5938}\par}
\vspace{8pt}
{\small 31 December 2026\par}
\endgroup
\vspace{4pt}
\begin{abstract}
Kaski proved computationally that no perfect Steiner triple system of order
19 exists. We give a Lean 4 proof stated for ordinary three-element blocks.
We extract a finite refutation from the author's earlier Lean submission
on a Steiner four-design and prove the change of representation in both
directions. At a distinguished block, three matchings encode all known
incidences. We characterize the absence of short cycles there by pairwise
Hamiltonicity, triangle freedom and distinct open neighbourhoods. We
then count the possible first exterior blocks in terms of pentagons
and coloured hexagons. Every uncovered pair has five to nine locally
allowed third points at order 19. For every even exterior size
\(m\ge 12\) we prove in Lean the exact range for each number of
common neighbours. For even \(m\ge 18\) one seed realizes all twelve
possibilities. A bivariate enumerator gives \(43\,576\)
admissible third matchings for two fixed alternating matchings, in
\(498\) classes up to colour permutation. The admissible fraction tends
to \(\mathrm e^{-1}\) as the exterior size grows. We determine the leading
contribution of symmetries. On the archived search trees, one ordering
of the rejection witnesses attains maximum coverage at every cardinality.
This explains why greedy assignment followed by Huffman coding minimizes
the common prefix code cost here, reducing the case records from
\(21\,080\,120\) to \(17\,370\,718\) bits. The original and two recoded
refutations can each be checked independently of the enumeration and
optimization arguments.
\end{abstract}


\section{Introduction}
\label{sec:intro}

Fix a block of a Steiner triple system and erase all triples disjoint from
that block. At order 19, this leaves 25 of the 57 triples. How much of
perfection can already be tested on those 25? And if the partial system
cannot be completed, what evidence suffices to check that conclusion
without trusting a search program?

A Steiner triple system of order \(v\), written \(\STS(v)\), has a
three-element block through every pair of distinct points, uniquely.
For two points, delete their common block's three points. The remaining
blocks through the first and through the second point induce two matchings
on the \(v-3\) survivors. Perfection requires their union to be a single
cycle for every pair. The main formal result of this paper is the following
known exclusion.

\begin{theorem}[Kaski {\cite{Kaski2005}}, formalized here]\label{thm:main}
No perfect Steiner triple system exists on a set of cardinality \(19\).
\end{theorem}

\noindent
Kaski's conference abstract \cite{KaskiAbstract2005} explains that it
suffices to check the \(2\,591\) anti-Pasch systems of this order.
The classification by Kaski and \"Osterg{\aa}rd \cite{KaskiOstergard2004}
contains \(11\,084\,874\,829\) isomorphism classes in all.
The cycle-vector data in Colbourn et al.\ \cite[Sec.~2.4, Table~6]{ColbournEtAl2010}
also imply Theorem~\ref{thm:main}. The formal proof below uses no input
list of complete systems.

\subsection{From a four-design to a triple system}
The starting point is the author's earlier Lean submission to
Goldbach Proofs under the account \texttt{polarisL1n}
\cite{Goldbach2026}. Its stated goal was to exclude minimum cycle
type~7 in a Steiner \(4\)-\((21,5,1)\) design. Fixing two points of
such a design and deleting them from the blocks containing both gives
a triple system on the remaining 19 points. This explains the
order and the use of 21 storage locations in the original code.

Two intermediate results have wider scope than that application.
One chooses a minimal frame for a finite table. The other excludes
every such frame. Neither takes a four-design as an argument.
The earlier submission supplied the normalization, bit-level
interpreter, soundness proof and search data. We retain 60 of
its modules with their original import names.

What remains is a question of mathematical scope. Does every perfect
\(\STS(19)\) supply just such a table? Are its 21 storage locations,
diagonal values or short-cycle tests extra restrictions? We answer by
defining the incidence structure first and giving a bidirectional
representation proof in Lean before importing the exclusion. Positive
examples test the quantifiers. The final statement works for any type of
cardinality 19.

\subsection{What the search reveals}
Three results complement the formal exclusion.
\begin{enumerate}
\item
The three matchings at a distinguished block form a properly
edge-coloured cubic graph. Section~\ref{sec:seed} characterizes precisely
when the known triples already contain a forbidden cycle. The criterion
has a Lean proof for all even exterior sizes \(m\ge8\).
We also characterize the first block disjoint from the distinguished
one. The only new obstruction is a mixed 6-cycle. Counting how often
different tests detect the same triple leads to the pentagon and
hexagon terms in Theorem~\ref{thm:first}. Theorem~\ref{thm:branch}
shows why the first step must branch even at the best chosen pair
at order 19. Theorem~\ref{thm:spectrum} proves sharpness for every
even \(m\ge12\) by replacing a vertex at which a new block is allowed.
\item
For two fixed alternating matchings we mark the triangles and pairs of
equal open neighbourhoods contributed by a third matching. The marked
structures occupy disjoint intervals. Contracting them gives a
two-variable enumerator, a limiting law and an estimate of the
contribution of symmetries. At \(m=16\) this accounts for every one of
the \(498\) starting rows up to colour-permuting isomorphism.
\item
The completion search is a refutation tree. Many rejected branches have
several short cycles that could explain the rejection. Exploiting this
freedom shortens the case records by \(17.60\%\). We prove the
interpreter sound for \emph{arbitrary} decoding functions. A single
order of witnesses realizes all 57 maximum coverages simultaneously,
even though one size admits two optimal sets. This gives an optimal
prefix code. A second proof bounds the cost directly from incidence
counts. We prove in Lean how to obtain the
counts from a traversal and how to assemble accepted words of the
stated lengths. The exact gaps are 341 bits without a length cap
and \(1\,114\) bits under a cap of seven.
\end{enumerate}
The analytic enumeration is an ordinary mathematical proof. Sections
\ref{sec:verification}--\ref{sec:experiments} specify which claims are
formalized, which were measured and which serve as independent checks.
We make no priority claim about formalizing the exclusion.

\subsection{Related formal work}
Edmonds and Paulson \cite{EdmondsPaulson2021} develop combinatorial design
theory in Isabelle. Lean developments include Bruck--Ryser--Chowla
\cite{WangUskuplu2026}, libraries of Steiner quasigroups
\cite{FormalPapersSTS}, work on existence \cite{Wilder2026} and selected
results on alternating cycles \cite{ShaoEtAl2026}. A closely related
formal calculation concerns the unrestricted matching recurrence
\cite{Damred2026}. The search in this article uses the finite refutation
from the author's earlier submission \cite{Goldbach2026}.

For certification of exhaustive search, precedents include a verified
checker for sorting networks \cite{CruzFilipeSchneiderKamp2015},
a SAT-based treatment of Lam's problem \cite{BrightEtAl2021}, a formal
Ramsey calculation \cite{GauthierBrown2024} and end-to-end verification
of Keller's conjecture \cite{GallicchioEtAl2026}. Work on proof
skeletons \cite{ReevesEtAl2023} and streaming LRAT in Lean
\cite{Szeider2026} addresses the cost of communicating evidence.
Here a few bits specify a pair or a local obstruction. The verifier
reconstructs the candidate set and its own proof obligations directly
from the combinatorics.
\section{From block systems to finite tables}\label{sec:specification}

\subsection{A public specification}
A system \(S=(V,\mc B)\) has \(\mc B\subseteq\binom V3\), and each
two-element subset of \(V\) lies in exactly one member of \(\mc B\).
In Lean the field \lean{blocks} has type \lean{Set (Finset V)}. The
other two fields assert block size and unique coverage. No finiteness
or inhabitance assumption is built into the structure. The order
hypothesis is stated separately.

For \(x\ne y\), let \(x*y\) be the third point. Put \(x*x=x\).

\begin{proposition}\label{prop:operation}
On a fixed type the block structures are in bijection with operations
satisfying
\[
 x*x=x,\qquad x*y=y*x,\qquad x*(x*y)=y.
\]
\end{proposition}
\begin{proof}
In the block model the same three-element block proves commutativity
and the last identity off the diagonal. Conversely these identities
make left translation by \(x\) an involution fixing \(x\). If
\(x*y=x\), applying it again gives \(y=x\). Commutativity deals with
\(x*y=y\). Take all triples \(\{x,y,x*y\}\) with \(x\ne y\). Any two
members of such a triple multiply to the remaining member. Thus every
pair determines its block, independently of the choice of generators
of the triple. The operations agree on rebuilding, and every original
block is recovered from any of its pairs.
\end{proof}

The equivalence \lean{SteinerTripleSystem.equivOperation} proves both
inverse laws. For distinct \(x,y\) write
\(X_{xy}=V\setminus\{x,y,x*y\}\), and put \(M_x(t)=x*t\),
\(M_y(t)=y*t\) on \(X_{xy}\). Left translations by \(x,y\) preserve the
deleted triple, so the restrictions are well defined. Both are
fixed-point-free. If \(M_x(t)=M_y(t)\), the pair formed by \(t\) and
that common value has two completions, a contradiction.

The \emph{cycle graph} \(L_{xy}\) is the simple graph on \(X_{xy}\)
with these two matchings as edges. Equivalently, \(u,v\) are adjacent if
\(\{x,u,v\}\in\mc B\) or \(\{y,u,v\}\in\mc B\).
The latter characterization is \lean{adj_iff_blocks}. We call \(S\)
\emph{perfect} if each \(L_{xy}\) admits a Hamilton cycle. This is the
definition in Lean, using a closed Mathlib walk satisfying
\lean{IsHamiltonianCycle}. The multiset of component orders is the
\emph{cycle type}, with repetitions retained.

\begin{lemma}\label{lem:closed}
Let \(f,g\) be fixed-point-free involutions on a nonempty finite set \(X\),
with \(f(t)\ne g(t)\) everywhere. Their simple union is a disjoint union
of even cycles, each of length at least four. Its closed subsets, meaning
sets invariant under both \(f,g\), are exactly the unions of components.
The graph is Hamiltonian if and only if it is connected. When
\(\card X=16\) these conditions are equivalent to the absence of a
closed subset of size \(4,6\) or \(8\).
\end{lemma}
\begin{proof}
Every vertex has exactly two distinct neighbours. Within a component
follow edges without immediately backtracking. A repeated vertex closes
a cycle, and degree two leaves no edge from that cycle to any further
vertex of the component. The edges alternate in colour, and there is
no parallel pair. Closure propagates along each walk, and the component
of any vertex is itself closed. Thus disconnectedness gives a nonempty
closed component of size at most half the order, and any nonempty proper
closed set prevents connectedness. On 16 vertices the possible sizes of
the smaller component are \(4,6,8\). A spanning cycle uses both incident
edges everywhere and hence uses every edge.
\end{proof}

In the formal proof \lean{MatchingPair.component_cycle} works on an
arbitrary finite type. The parity argument restricts one of the perfect
matchings to a component. The general half-order criterion has an
explicit nonempty hypothesis. The special case at 16 follows from the
cardinality equation, so an empty graph cannot supply a spurious
witness. The seven cycle types in \cite{ColbournEtAl2010} are the
partitions of 16 into even parts at least four. The lemma
\lean{cycleType_options} lists them explicitly,
\[
 (4,4,4,4),\ (4,4,8),\ (4,6,6),\ (4,12),\ (6,10),\ (8,8),\ (16).
\]
By \lean{perfect_iff_cycleType_16}, perfection is equivalent to the
last type at \emph{every} pair. Both proofs precede the inclusion of
any search code.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
point/.style={circle,fill=white,draw=Slate,line width=.4pt,minimum size=4.7mm,inner sep=.25pt},
first/.style={Blue,line width=1.25pt}, second/.style={Rust,line width=1.25pt,dash pattern=on 2.8pt off 1.5pt}]
\coordinate (p0v0) at (1.5935,0.6435);
\coordinate (p0v1) at (1.5935,-0.6435);
\coordinate (p0v2) at (0.3065,-0.6435);
\coordinate (p0v3) at (0.3065,0.6435);
\draw[first] (p0v0) -- (p0v1);
\draw[second] (p0v1) -- (p0v2);
\draw[first] (p0v2) -- (p0v3);
\draw[second] (p0v3) -- (p0v0);
\node[point] at (p0v0) {7};
\node[point] at (p0v1) {17};
\node[point] at (p0v2) {16};
\node[point] at (p0v3) {15};
\node[text=Slate,font=\sffamily\footnotesize] at (0.95,0) {4-cycle};
\coordinate (p1v0) at (4.4800,1.8200);
\coordinate (p1v1) at (5.3900,1.5762);
\coordinate (p1v2) at (6.0562,0.9100);
\coordinate (p1v3) at (6.3000,0.0000);
\coordinate (p1v4) at (6.0562,-0.9100);
\coordinate (p1v5) at (5.3900,-1.5762);
\coordinate (p1v6) at (4.4800,-1.8200);
\coordinate (p1v7) at (3.5700,-1.5762);
\coordinate (p1v8) at (2.9038,-0.9100);
\coordinate (p1v9) at (2.6600,-0.0000);
\coordinate (p1v10) at (2.9038,0.9100);
\coordinate (p1v11) at (3.5700,1.5762);
\draw[first] (p1v0) -- (p1v1);
\draw[second] (p1v1) -- (p1v2);
\draw[first] (p1v2) -- (p1v3);
\draw[second] (p1v3) -- (p1v4);
\draw[first] (p1v4) -- (p1v5);
\draw[second] (p1v5) -- (p1v6);
\draw[first] (p1v6) -- (p1v7);
\draw[second] (p1v7) -- (p1v8);
\draw[first] (p1v8) -- (p1v9);
\draw[second] (p1v9) -- (p1v10);
\draw[first] (p1v10) -- (p1v11);
\draw[second] (p1v11) -- (p1v0);
\node[point] at (p1v0) {2};
\node[point] at (p1v1) {9};
\node[point] at (p1v2) {14};
\node[point] at (p1v3) {6};
\node[point] at (p1v4) {12};
\node[point] at (p1v5) {10};
\node[point] at (p1v6) {3};
\node[point] at (p1v7) {18};
\node[point] at (p1v8) {8};
\node[point] at (p1v9) {13};
\node[point] at (p1v10) {11};
\node[point] at (p1v11) {5};
\node[text=Slate,font=\sffamily\footnotesize] at (4.48,0) {12-cycle};
\coordinate (p2v0) at (10.8000,2.1200);
\coordinate (p2v1) at (11.6113,1.9586);
\coordinate (p2v2) at (12.2991,1.4991);
\coordinate (p2v3) at (12.7586,0.8113);
\coordinate (p2v4) at (12.9200,0.0000);
\coordinate (p2v5) at (12.7586,-0.8113);
\coordinate (p2v6) at (12.2991,-1.4991);
\coordinate (p2v7) at (11.6113,-1.9586);
\coordinate (p2v8) at (10.8000,-2.1200);
\coordinate (p2v9) at (9.9887,-1.9586);
\coordinate (p2v10) at (9.3009,-1.4991);
\coordinate (p2v11) at (8.8414,-0.8113);
\coordinate (p2v12) at (8.6800,-0.0000);
\coordinate (p2v13) at (8.8414,0.8113);
\coordinate (p2v14) at (9.3009,1.4991);
\coordinate (p2v15) at (9.9887,1.9586);
\draw[first] (p2v0) -- (p2v1);
\draw[second] (p2v1) -- (p2v2);
\draw[first] (p2v2) -- (p2v3);
\draw[second] (p2v3) -- (p2v4);
\draw[first] (p2v4) -- (p2v5);
\draw[second] (p2v5) -- (p2v6);
\draw[first] (p2v6) -- (p2v7);
\draw[second] (p2v7) -- (p2v8);
\draw[first] (p2v8) -- (p2v9);
\draw[second] (p2v9) -- (p2v10);
\draw[first] (p2v10) -- (p2v11);
\draw[second] (p2v11) -- (p2v12);
\draw[first] (p2v12) -- (p2v13);
\draw[second] (p2v13) -- (p2v14);
\draw[first] (p2v14) -- (p2v15);
\draw[second] (p2v15) -- (p2v0);
\node[point] at (p2v0) {1};
\node[point] at (p2v1) {4};
\node[point] at (p2v2) {7};
\node[point] at (p2v3) {17};
\node[point] at (p2v4) {9};
\node[point] at (p2v5) {2};
\node[point] at (p2v6) {6};
\node[point] at (p2v7) {14};
\node[point] at (p2v8) {8};
\node[point] at (p2v9) {13};
\node[point] at (p2v10) {15};
\node[point] at (p2v11) {16};
\node[point] at (p2v12) {11};
\node[point] at (p2v13) {5};
\node[point] at (p2v14) {12};
\node[point] at (p2v15) {10};
\node[text=Slate,font=\sffamily\footnotesize] at (10.80,0) {16-cycle};
\draw[Pale,line width=.6pt] (7.45,-2.40)--(7.45,2.40);
\node at (3.36,-2.72) {Pair $\{0,1\}$, omitted block $\{0,1,4\}$};
\node at (10.80,-2.72) {Pair $\{0,3\}$, omitted block $\{0,3,18\}$};
\end{tikzpicture}
\caption{Two links in the same cyclic system. Solid edges come from
point \(0\), dashed edges from the other point of the chosen pair.
The two different omitted blocks explain the change of vertex labels.}
\label{fig:links}
\end{figure}

\begin{example}\label{ex:cyclic}
Develop \(\{0,1,4\},\{0,2,9\},\{0,5,11\}\) by translation in
\(\Z/19\Z\). Their ordered differences cover the 18 nonzero residues
exactly once, giving an \(\STS(19)\). The set
\(\{7,17,16,15\}\) is closed at \(0,1\), but the graph at \(0,3\) is a
16-cycle (Figure~\ref{fig:links}). The example module constructs
the system, proves failure of perfection and certifies an explicit
alternating tour at the latter pair. It also constructs the Fano plane
using binary addition on nonzero three-bit vectors and proves every
system of order 7 or 9 perfect by the component-size bound.
\end{example}

\subsection{The table representation in the four-design proof}

The storage type of \lean{Sts19.Space} is \(P=\lean{Fin 21}\).
An instance \(D\) supplies a 19-element subset \(Y\subseteq P\)
and a total function \(f:P^2\longrightarrow P\). On distinct points of
\(Y\) it requires commutativity, membership and distinctness of the
third point, and \(f(x,f(x,y))=y\). Its final field, \lean{barrier},
forbids a set of size \(4,6,8\) in
\(Y\setminus\{x,y,f(x,y)\}\) closed under \(f(x,-),f(y,-)\).
The separate predicate \lean{Whole} requires \(f(Y,Y)\subseteq Y\).
Only inclusion of the diagonal values adds anything.

\begin{proposition}[Representation]\label{prop:bridge}
Suppose \(\card V=19\). A fixed block system \(S\) on \(V\) is perfect
if and only if there exist a space \(D=(Y,f)\) and an injection
\(j:V\hookrightarrow P\) with image \(Y\) such that
\[
 f(jx,jy)=j(x*y)\quad(x\ne y),\qquad \lean{Whole}\ D.
\]
For the forward construction one may prescribe any injection and arbitrary
filler values outside \(Y^2\). In the converse, \lean{Whole} is unnecessary.
\end{proposition}
\begin{proof}
For a chosen \(j\) transport the operation along the bijection to its
image, including the idempotent diagonal. Extend elsewhere by the
prescribed values. Mapping sets by \(j\) gives a cardinality-preserving
correspondence of the two residual vertex sets and of their closed
subsets. In fact every pair used in testing closure is off the
diagonal in \(Y^2\), so agreement on these pairs suffices in both
directions. Lemma~\ref{lem:closed} proves exactly the required equivalence.

Conversely any space can be decoded on the subtype \(Y\) by retaining
all off-diagonal entries and replacing \(f(x,x)\) by \(x\). This is
an operation of Proposition~\ref{prop:operation}. The same transport of
closed sets proves its perfection. Re-encoding retains \(Y\) and every
specified off-diagonal entry. Decoding an encoding gives an operation
isomorphic to the original one by \(j\).
\end{proof}

In Lean, \lean{barrier_transport} supplies the closure argument for
\lean{perfect_iff_representable}. The reverse construction is verified
by \lean{decode_perfect}. The round trip in \lean{encode_decode} is up
to the displayed equivalence of points. Literal equality of the padding, or of an
arbitrary input diagonal, is neither required nor true in general.
The local import closure of \lean{PerfectSTS19.Equivalence} contains
eleven modules. None imports a case record, the catalogue or either
nonexistence statement.

\subsection{Canonicalization}\label{sec:frame}

A frame assigns labels \(17,18,19\) to the points of an ordered block.
Starting at any exterior point and following the first and second links
alternately assigns labels \(1,\ldots,16\). Perfection makes this a
bijection. Reading the third matching gives a word of length 16, whose
\(i\)-th letter is the label of the mate of \(i\) at centre 19.
The earlier theorem \lean{Sts19.Frame.exists_canon} chooses a
lexicographically least word among all frames of a hypothetical system.
Existence suffices even if several frames yield the same word.

At the chosen block, reordering its three points in six ways and
choosing one of sixteen starts gives 96 possible comparison frames. A reordering
fixes which edge is followed first. There is no further factor of two
for orientation. Each comparison is with a genuine frame of the same
system. A partial comparison rules out a branch only when the common
prefix and a strictly smaller next entry are already forced. This
is the reason that using comparisons at just the chosen block is
sound even though the initial minimization ranged over all blocks.
Section~\ref{sec:verification} explains the checked implementation.
\section{What a single block determines}\label{sec:seed}

Let \(D=\{a,b,c\}\) be disjoint from a set \(X\) of even cardinality
\(m\ge8\). Take three pairwise edge-disjoint perfect matchings
\(M_i\) on \(X\), one for each \(i\in D\). The \emph{seed} consists of
\(D\) and all \(\{i,x,M_i(x)\}\), once per edge. These are exactly
the blocks meeting \(D\) when the seed comes from a full system.
The exterior graph \(H\) is cubic, with the three matchings as its colour
classes. The use of such graphs and of seeds in classification has
precedents \cite{KaskiOstergard2004,GoedgebeurOstergard2022}.
The following local test addresses perfection.

For distinct \(p,q\), take the known triples containing exactly one of
\(p,q\) and delete that point from each. These edges form the partial
two-link graph at \(p,q\). Any common third point already known is
isolated. A \emph{short cycle} in this section means a cycle of length
strictly less than \(m\). A seed is \emph{admissible} if no pair has such
a cycle. This terminology imposes no extendibility requirement.

\begin{theorem}[Local criterion]\label{thm:local}
The seed is admissible if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
\item each union of two colour classes is Hamiltonian,
\item \(H\) is triangle-free, and
\item distinct exterior vertices have different open neighbourhoods in \(H\).
\end{enumerate}
In particular these conditions are necessary at each block of a perfect
triple system of order \(m+3\).
\end{theorem}

\begin{proof}
The two partial matchings at a pair are disjoint. Every cycle alternates
and is saturated in both colours. Its vertices and edges persist in any
completion. In particular no such vertex can be selected later as the
third point for the pair, since it already has a known mate in each link.

For two centres \(i,j\), the graph on \(X\) is exactly \(M_i\cup M_j\).
This proves (i) is necessary and sufficient for those pairs. Assume (i)
in the remaining cases.

For a centre \(i\) and \(x\in X\), let \(j,k\) be the other centres.
The remaining \(i\)-link has the edge \(jk\) and the \(M_i\)-edges
away from \(x,M_i(x)\). The remaining \(x\)-link consists of just
\(jM_j(x)\) and \(kM_k(x)\). A cycle must use both of the latter edges.
It exists precisely when \(M_j(x),M_k(x)\) form an \(i\)-edge. This gives
a 4-cycle in the link and a triangle in \(H\). Conversely every triangle
uses all three colours. Taking a vertex \(x\) and the colour \(i\) of
the opposite edge recovers the obstruction.

For two exterior points \(x,y\), each edge joins a centre \(i\) to
\(M_i(x)\) or \(M_i(y)\). If \(xy\) is an \(i\)-edge, both incidences
at \(i\) disappear. A cycle thus has length 4 or 6. A 4-cycle on two
centres \(i,j\) would give
\[
 u=M_i(x)=M_j(y),\qquad v=M_j(x)=M_i(y).
\]
Then \(x,u,y,v\) form a 4-cycle in \(M_i\cup M_j\), contrary to (i).
A 6-cycle uses all three centres and precisely the three neighbours of
each of \(x,y\). Conversely vertices with equal open neighbourhoods are
nonadjacent. Their six incidences form a simple 2-regular bipartite
graph on six vertices and hence a single 6-cycle. These are exactly the
obstructions in (iii). Since \(m\ge8\), both lengths are short.
\end{proof}

In Lean a set is \emph{closed at \(p\)} if each of its members has a
known mate in the set through \(p\). A nonempty set closed at both
\(p,q\) supports two total matchings there. It cannot contain \(p,q\)
or a common third point. A cycle gives such a set, and such a finite
set contains a cycle. Thus requiring every such support to have size
at least \(m\) expresses the partial-cycle test even at an uncovered
pair. The Lean statement \lean{Seed.Triple.noShort_iff} equates this
closed-support condition with \textup{(i)--(iii)}. The argument above
identifies it with the partial-cycle test. The construction at any
given block and its necessary conditions are
\lean{Seed.Frame.of_block} and \lean{Seed.Frame.necessary}.

\subsection{Adding the first exterior block}\label{sec:first}

How much does the test strengthen when one more block is known?
Suppose the seed is admissible. Write \(ix=M_i(x)\) and compose
from right to left. A three-set \(T\subseteq X\) repeats no pair if
and only if it is independent in \(H\). Call such a set \emph{allowed}
if the enlarged partial system still has no short cycle. For \(x\in X\)
and \(\{a,b,c\}=D\) put
\[
 T(x,a)=\{x,abx,acx\}.
\]
We call \((x,a)\) a \emph{flag} of this three-set, anchored at \(x\).
The order of \(b,c\) does not matter.

\begin{lemma}\label{lem:flag}
An independent triple fails the test precisely when it has a flag.
Every new short cycle then has length six.
\end{lemma}
\begin{proof}
A pair can gain a link edge only if exactly one of its points belongs
to \(T\). Write \(T=\{x,y,z\}\) with \(x\) that point. A new cycle
uses the new edge \(yz\), so the old path between its ends has odd length.
If the partner of \(x\) is exterior, the old graph is bipartite with
\(y,z\) on the same side. This leaves only a centre \(a\) as partner.

The path now begins and ends with an \(a\)-link edge. An edge \(yz\)
of colour \(a\) would violate independence. The only two old
\(x\)-link edges are \(b\) to \(bx\) and \(c\) to \(cx\).
Accordingly the path, up to reversal, is
\[
 y,\quad bx,\quad b,\quad c,\quad cx,\quad z.
\]
This forces \(y=abx\) and \(z=acx\). Conversely these equations give
the path, with distinct vertices by disjointness of the matchings
and independence of \(T\). The resulting 6-cycle is short.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
va/.style={circle,draw=Slate,fill=white,inner sep=.7pt,minimum size=5.8mm,font=\small},
chosen/.style={fill=Ink,text=white,draw=Ink},
ca/.style={Blue,line width=1.1pt},
cb/.style={Teal,line width=1.1pt,dash pattern=on 3pt off 1.3pt},
cc/.style={Rust,line width=1.1pt,dash pattern=on 1.2pt off 1.2pt},
cx/.style={Rust,line width=1pt,dash pattern=on 3pt off 1.3pt}]
\begin{scope}[xshift=0.000cm]
\draw[ca] (-0.730,1.195)--(-1.460,0.000);
\node[font=\small,text=Ink] at (-1.413,0.771) {$a$};
\draw[cx] (-1.460,0.000)--(-0.730,-1.195);
\node[font=\small,text=Ink] at (-1.413,-0.771) {$x$};
\draw[ca] (-0.730,-1.195)--(0.730,-1.195);
\node[font=\small,text=Ink] at (-0.000,-1.542) {$a$};
\draw[cx] (0.730,-1.195)--(1.460,-0.000);
\node[font=\small,text=Ink] at (1.413,-0.771) {$x$};
\draw[ca] (1.460,-0.000)--(0.730,1.195);
\node[font=\small,text=Ink] at (1.413,0.771) {$a$};
\draw[cx] (0.730,1.195)--(-0.730,1.195);
\node[font=\small,text=Ink] at (-0.000,1.542) {$x$};
\node[va,chosen] at (-0.730,1.195) {$y$};
\node[va] at (-1.460,0.000) {$u$};
\node[va] at (-0.730,-1.195) {$b$};
\node[va] at (0.730,-1.195) {$c$};
\node[va] at (1.460,-0.000) {$v$};
\node[va,chosen] at (0.730,1.195) {$z$};
\node[font=\small] at (0,-2.12) {Mixed link};
\end{scope}
\begin{scope}[xshift=4.750cm]
\draw[cb] (0.000,1.380)--(-1.389,0.426);
\node[font=\small,text=Ink] at (-0.896,1.165) {$b$};
\draw[ca] (-1.389,0.426)--(-0.858,-1.116);
\node[font=\small,text=Ink] at (-1.449,-0.445) {$a$};
\draw[cb] (-0.858,-1.116)--(0.858,-1.116);
\node[font=\small,text=Ink] at (-0.000,-1.440) {$b$};
\draw[ca] (0.858,-1.116)--(1.389,0.426);
\node[font=\small,text=Ink] at (1.449,-0.445) {$a$};
\draw[cc] (1.389,0.426)--(0.000,1.380);
\node[font=\small,text=Ink] at (0.896,1.165) {$c$};
\node[va,chosen] at (0.000,1.380) {$x$};
\node[va] at (-1.389,0.426) {$u$};
\node[va,chosen] at (-0.858,-1.116) {$y$};
\node[va,chosen] at (0.858,-1.116) {$z$};
\node[va] at (1.389,0.426) {$v$};
\node[font=\small] at (0,-2.12) {Lost flag};
\end{scope}
\begin{scope}[xshift=9.500cm]
\draw[cb] (0.000,1.380)--(-1.264,0.690);
\node[font=\small,text=Ink] at (-0.816,1.335) {$b$};
\draw[ca] (-1.264,0.690)--(-1.264,-0.690);
\node[font=\small,text=Ink] at (-1.631,0.000) {$a$};
\draw[cc] (-1.264,-0.690)--(-0.000,-1.380);
\node[font=\small,text=Ink] at (-0.816,-1.335) {$c$};
\draw[cb] (-0.000,-1.380)--(1.264,-0.690);
\node[font=\small,text=Ink] at (0.816,-1.335) {$b$};
\draw[ca] (1.264,-0.690)--(1.264,0.690);
\node[font=\small,text=Ink] at (1.631,-0.000) {$a$};
\draw[cc] (1.264,0.690)--(0.000,1.380);
\node[font=\small,text=Ink] at (0.816,1.335) {$c$};
\node[va,chosen] at (0.000,1.380) {$x$};
\node[va] at (-1.264,0.690) {$u$};
\node[va,chosen] at (-1.264,-0.690) {$y$};
\node[va] at (-0.000,-1.380) {$w$};
\node[va,chosen] at (1.264,-0.690) {$z$};
\node[va] at (1.264,0.690) {$v$};
\node[font=\small] at (0,-2.12) {Three flags};
\end{scope}
\end{tikzpicture}
\caption{The edge \(yz\) closes a cycle in the link at \(x,a\) (left).
In \(H\), a pentagon can make the proposed triple dependent (middle).
A hexagon with equal colours on opposite edges gives three flags on
the same triple (right). Dark vertices belong to the proposed triple.
Here \(u=bx=ay\), \(v=cx=az\) and \(w=cy=bz\) in the right panel.}
\label{fig:flags}
\end{figure}

\begin{theorem}[First-block count]\label{thm:first}
Let \(p\) count simple 5-cycles in \(H\) and \(r\) count simple 6-cycles
whose opposite edges have the same colour. Count unoriented cycles,
allowing chords. The number of allowed triples is
\begin{equation}\label{eq:first}
 N=\frac{m(m-2)(m-10)}6+2p+4r.
\end{equation}
\end{theorem}
\begin{proof}
The number of independent triples is
\(\binom m3-(3m/2)(m-2)+3m\).
Indeed, after subtracting at each edge we restore the triples containing
two edges once, and there are no triangles. We count the distinct
independent triples hit by the \(3m\) flags.

\emph{Lost flags.} Put \(u=bx=ay\) and \(v=cx=az\), as in
Figure~\ref{fig:flags}. The pairs \(xy,xz\) are nonedges by triangle
freedom. If \(yz\) is an edge, its colour is \(b\) or \(c\). With
colour \(b\) we obtain the pentagon \(x,u,y,z,v,x\) with colours
\(b,a,b,a,c\). Interchanging \(b,c\) covers the other case.
Every properly three-edge-coloured pentagon has colour multiplicities
\(2,2,1\). Starting at either end of its uniquely coloured edge and
traversing that edge last recovers just such a flag. Thus \(2p\)
flags are lost.

\emph{Repeated flags.} At a given anchor a triple has at most one
flag. For if colours \(a,b\) both work, \(abx=bax\) would give an
alternating square. The other identification gives \(abx=bcx\) and
\(acx=bax\), so \(babx=abax=cx\). The two directions along a
Hamilton cycle of length \(m\ge8\) cannot meet after three steps.

Suppose the independent triple above also has a flag at \(y\), of
colour \(d\). Both \(dx,dz\) must be neighbours of \(y\).
If \(d=a\), then \(y\) has the same neighbours \(u,v,ax\) as \(x\).
If \(d=c\), then \(cx=v=by\), since \(ay=u\) and \(cy\ne cx\).
This forces \(cz=ay=u\), making \(u,v\) open twins with neighbours
\(x,y,z\). Both cases are impossible. Thus \(d=b\), and \(bx=ay\)
forces \(bz=cy\). The latter equality gives a third flag at \(z\),
of colour \(c\).

We have obtained a hexagon \(x,u,y,cy,z,v,x\) with successive colours
\(b,a,c,b,a,c\). Its intermediate vertices lie outside the triple
and are pairwise distinct by proper colouring. Conversely, either
alternating vertex class of such a hexagon is independent by triangle
freedom and has three flags. The flags determine the three intermediate
vertices, hence the cycle. There are exactly \(2r\) triples of
multiplicity three. All other hits have multiplicity one. Subtracting
\(3m-2p-4r\) from the independent count gives~\eqref{eq:first}.
\end{proof}

\begin{example}
For \(m=10\) alternate \(a,b\) on the cycle \(0,1,\ldots,9,0\)
and take \(cx=x+5\pmod{10}\). The three pairs of colours are
Hamiltonian and the cubic graph is bipartite with no open twins.
There are five relevant hexagons, obtained by rotating
\((0,1,2,7,6,5)\). Each has a chord, here \(1,6\).
Indeed such a hexagon uses two diameters, and its other four edges
give two opposite paths of length two along the rim. Thus \(p=0\),
\(r=5\) and \(N=20\). Counting only induced hexagons would give zero.
\end{example}

\subsection{How much must the search branch?}\label{sec:branch}

\begin{theorem}\label{thm:branch}
For an uncovered pair \(y,z\), let \(s\) be its number of common
neighbours in \(H\). The number of allowed third points lies in
\[
 \begin{array}{c@{\qquad}ccc}
 \toprule
 s&0&1&2\\
 \midrule
 \text{range}&[m-11,m-8]&[m-11,m-7]&[m-10,m-8]\\
 \bottomrule
 \end{array}
\]
In particular every pair has an allowed extension when \(m\ge12\).
At order 19 the first choice has between five and nine possibilities,
regardless of the pair selected.
\end{theorem}
\begin{proof}
Open twins are absent, so \(s\le2\). There are \(m-8+s\) candidates
before the cycle test. An endpoint flag uses a common neighbour for
its two-step path to the other endpoint. This gives at most \(2s\)
failures. For a flag of colour \(a\) anchored at the new vertex,
that vertex is either \(b(ay)=c(az)\) or \(c(ay)=b(az)\).
Both equalities together would give an alternating square. Thus at
most three further candidates fail, proving the case \(s=0\).

If \(ay=bz=u\), a new-vertex flag of colour \(a\) forces the new
vertex to be \(cu\), since \(bu=z\) is unavailable. Colour \(b\)
forces the same vertex. These two colours cannot both work at that
anchor. At most two further candidates fail when \(s=1\).

For \(s=2\) we can write \(ay=bz=u\), \(by=cz=v\) after relabelling.
Indeed the two ordered pairs of colours have different first and
different second entries, and a reversal would give an alternating
square. A new-vertex flag of colour \(b\) would force \(cu=av\),
making \(u,v\) open twins. Colours \(a,c\) can only give \(cu,av\)
respectively. These are already hit by endpoint flags \(T(y,c)\)
and \(T(z,a)\). Both are candidates by triangle freedom and they
are distinct by the same twin argument. Hence at least two and at
most four of the \(m-6\) candidates fail.
\end{proof}

The Lean development uses closed supports also after adding a block.
In the namespace \lean{Seed.Triple}, \lean{extend_iff} proves
Lemma~\ref{lem:flag} in this language. The directed counts \(P,R\)
used by \lean{extension_formula} record a starting vertex and three
ordered colours. The tours above give \(P=2p\) and \(R=12r\).
Lean proves \(6N+18m=m((m-4)(m-8)+6)+6P+2R\), avoiding a negative
term at \(m=8\). The bounds are \lean{domain_cases} and
\lean{domain_16}. The interpretation of the directed counts as
unoriented cycles is the argument in the proof above.

In the \(498\) representatives counted below, each graph has \(272\)
independent triples. Exactly \(17\,746\) of the \(135\,456\) proposals
have one flag and \(604\) have three. The \(117\,106\) allowed choices
range from \(226\) to \(248\) per seed. All six endpoints of the
three intervals in Theorem~\ref{thm:branch} occur. These are direct
computations on fixed vertex sets, without quotienting the choices
by the automorphism group of a seed.
\subsection{Exact ranges and simultaneous attainment}\label{sec:attain}

Write \(D_H(x,y)\) for the set of allowed third points of an uncovered
pair. Let \(d=m-|D_H(x,y)|\), so that \(d\) counts all excluded
points, including \(x,y\) themselves. We call \((s,d)\) the type of
the pair. The three intervals in Theorem~\ref{thm:branch} give twelve
types in all.

\begin{theorem}\label{thm:spectrum}
For every even \(m\ge12\), every one of the twelve types is realized
in an admissible seed. For even \(m\ge18\), a single seed suffices
for all twelve. For even \(m\ge20\), one can also require that the
twelve chosen pairs have a common allowed third point.
\end{theorem}

The construction uses the star product of two cubic graphs
\cite[Sec.~4.1]{BrinkmannEtAl2021}. What matters here is its effect
on the test for a new block.

\begin{lemma}\label{lem:star}
Let \(H,K\) be admissible exterior graphs with the same three colour
names. Delete \(p\in D_H(x,y)\) and any \(q\in V(K)\). Join the
former neighbours of \(p\) to those of \(q\), matching colours.
The new graph \(G\) is admissible. If \(\pi\) fixes \(V(H)-\{p\}\)
and sends \(V(K)-\{q\}\) to \(p\), then
\[
 D_G(x,y)=\pi^{-1}(D_H(x,y)).
\]
In particular the type of \(x,y\) is unchanged.
\end{lemma}
\begin{proof}
Each two-colour Hamilton cycle becomes a spanning path after deletion.
The two new edges of these colours join the paths into one cycle.
No triangle crosses a cut consisting of disjoint edges. Two vertices
in one factor with equal neighbourhoods would already have been twins,
as one sees by contracting the other factor. Vertices on opposite
sides have unequal neighbourhoods since each retains at least two
neighbours on its own side. Apply Theorem~\ref{thm:local}.

Neither \(x\) nor \(y\) was adjacent to \(p\), so their neighbourhoods
are unchanged. Independence of \(\{x,y,z\}\) with three distinct
vertices is thus equivalent to the same condition on \(x,y,\pi z\).
For an independent triple the three possible anchors in
Lemma~\ref{lem:flag} give exactly the following tests, each for some
ordering \(i,j,k\) of the colours.
\[
 \begin{array}{lll}
 y=ijx,& z=ikx &\text{(anchor \(x\))},\\
 x=ijy,& z=iky &\text{(anchor \(y\))},\\
 z=jix,& z=kiy &\text{(anchor \(z\))}.
 \end{array}
\]
The last test reads the two walks backwards. Every two-step walk
from \(x\) or \(y\) projects to the old walk of the same colours.
Thus every equality projects, and each lifts if its old target
differs from \(p\), which is the only vertex with a nonsingleton
fibre. A flag above \(p\) would project to a flag on the allowed
triple \(x,y,p\). This proves the identity. The domain and the
vertex set both grow by \(|V(K)|-2\), while \(s\) is unchanged.
\end{proof}

\begin{table}[tb]
\centering
\caption{Finite certificates for Theorem~\ref{thm:spectrum}. At the
least unpaired vertex read its partner from the next symbol, using
\texttt{a} through \texttt{p} for \(10,\ldots,25\). A dash imposes
no common third point. The first row supplies the second factor.}
\label{tab:spectrum}
\small
\begin{tabular}{@{}rll@{}}
\toprule
\(m\)&Third matchings&Common point\\
\midrule
10&\texttt{56789}&--\\
12&\texttt{3579ab}, \texttt{357a9b}, \texttt{3689ba}&--\\
14&\texttt{357b9cd}, \texttt{385badc}&--\\
16&\texttt{3579bedf}, \texttt{357dbfce}&--\\
18&\texttt{357fdhcge}&--\\
20&\texttt{357bicfdhj}&10\\
22&\texttt{3579dfilkhj}&8\\
24&\texttt{4jnlefaicgmk}&17\\
26&\texttt{lmk6gdjicpeno}&24\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}]
Take the first two matchings \(A,B\) of Section~\ref{sec:chords}
and use Table~\ref{tab:spectrum}. Here is the finite check.
For each row follow the alternating walks for each pair of colours
from zero, checking that all vertices occur before return. Check that
each neighbourhood has three pairwise nonadjacent members and that
the neighbourhoods are distinct. For each nonedge \(xy\) compute
\(s\) and start with the vertices outside
\(\{x,y\}\cup N(x)\cup N(y)\). Strike out the vertices satisfying
any of the three tests above. In the last four rows keep only pairs
for which the specified point survives. Recording \(s\) and \(m\)
minus the number of survivors gives all twelve types at each size
from 12 through 26, taking the union over the displayed matchings
at that size.

The last four rows represent every even residue modulo eight. Insert
the punctured ten-vertex graph of the first row at the common allowed
point. Lemma~\ref{lem:star} preserves all twelve types at once,
and any inserted vertex is a new common allowed point. Iteration
proves the theorem.
\end{proof}

The Lean module \lean{Sharp.Result} proves \lean{Seed.Triple.spectrum},
\lean{full_even} and \lean{joint_even}. Its finite certificates check
thirteen graphs and 96 specific pairs. An additional enumeration in
Python gives \(7,10,11,11\) as the largest numbers of types on one
admissible seed at \(m=10,12,14,16\), respectively. These four maxima
are computational observations. The construction concerns local
extensions only.

\subsection{Two chord patterns}\label{sec:chords}
Fix the first two matchings on \(X=\Z/m\Z\) by taking
\[
 A=\{\{2j,2j+1\}:0\le j<m/2\},\qquad
 B=\{\{2j+1,2j+2\}:0\le j<m/2\}.
\]
Call a third matching \(C\) a \emph{compatible row} if both \(A+C\)
and \(B+C\) are Hamiltonian, where \(+\) denotes union with colours
retained. For \(m\ge4\) this forbids common edges. Let
\(\tau(C)\) count triangles and \(\nu(C)\) count unordered pairs of
distinct vertices with equal open neighbourhoods, called open twins.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
dot/.style={circle,fill=white,draw=Slate,minimum size=5.2mm,inner sep=.25pt,font=\small},
fixA/.style={Blue,line width=1.2pt},fixB/.style={Teal,line width=1.2pt,dash pattern=on 3pt off 1.6pt},
chord/.style={Rust,line width=1.15pt}]
\draw[fixB] (0.30,0)--(1.10,0);
\draw[fixA] (1.10,0)--(2.25,0);
\draw[fixB] (2.25,0)--(3.40,0);
\draw[fixA] (3.40,0)--(4.20,0);
\draw[chord] (1.10,0) .. controls (1.65,1.08) and (2.85,1.08) .. (3.40,0);
\node[dot] at (1.10,0) {0};
\node[dot,fill=Ink,text=white,draw=Ink] at (2.25,0) {1};
\node[dot] at (3.40,0) {2};
\node[font=\small] at (2.25,-1.28) {Triangle at $0,1,2$};
\draw[fixB] (6.70,0)--(7.50,0);
\draw[fixA] (7.50,0)--(8.65,0);
\draw[fixB] (8.65,0)--(9.80,0);
\draw[fixA] (9.80,0)--(10.95,0);
\draw[fixB] (10.95,0)--(12.10,0);
\draw[fixA] (12.10,0)--(12.90,0);
\draw[chord] (7.50,0) .. controls (8.05,1.10) and (10.40,1.10) .. (10.95,0);
\draw[chord] (8.65,0) .. controls (9.20,-1.10) and (11.55,-1.10) .. (12.10,0);
\node[dot] at (7.50,0) {0};
\node[dot] at (8.65,0) {1};
\node[dot,fill=Ink,text=white,draw=Ink] at (9.80,0) {2};
\node[dot] at (10.95,0) {3};
\node[dot] at (12.10,0) {4};
\node[font=\small] at (9.80,-1.28) {Open twins at $1$ and $3$};
\draw[fixA] (3.47,1.43)--(4.09,1.43);\node[right,font=\small] at (4.1,1.43) {$A$};
\draw[fixB] (5.68,1.43)--(6.3,1.43);\node[right,font=\small] at (6.31,1.43) {$B$};
\draw[chord] (7.89,1.43)--(8.51,1.43);\node[right,font=\small] at (8.52,1.43) {$C$};
\end{tikzpicture}
\caption{The marked intervals in local coordinates. The central vertex
in dark ink is the only one whose \(C\)-mate is still free. Exchanging
\(A,B\) gives the other starting parity.}
\label{fig:intervals}
\end{figure}

Each triangle uses one chord of \(C\), necessarily \(\{s,s+2\}\).
For twins, their two sets of fixed-cycle neighbours are two-element
subsets of the same three-element set and must meet. Thus the twins
are two steps apart, say \(s+1,s+3\). Equality of neighbourhoods
forces the chords
\(\{s,s+3\},\{s+1,s+4\}\), which also suffice.
There is a unique interval start \(s\) for each occurrence when
\(m\ge8\). In particular, forbidding every chord of length three
would remove legal rows. For example, at \(m=16\) the admissible row
\[
 (0,3)(1,5)(2,7)(4,9)(6,11)(8,13)(10,14)(12,15)
\]
contains the chord \(\{0,3\}\).
Figure~\ref{fig:intervals} shows why one obstruction occupies three
positions and the other five.
\section{Enumerating the admissible rows}\label{sec:enumeration}

Let \(\mc H_m\) be the compatible rows and \(h_m=\card{\mc H_m}\).
For the two-vertex multigraph set \(h_2=1\), using a pair of parallel
edges as a cycle. The unrestricted numbers have several interpretations.
The value \(h_{16}=198\,144\) occurs for sequential pure 8-opt moves
\cite[Table~2]{Helsgaun2009}. The general number \(h_{2n}\) is the
signed Hultman number with indices \(n-1,1\)
\cite[Sec.~5]{GruseaLabarre2013}, with an earlier matching formula in
\cite{HanlonStanleyStembridge1992}. Related compatible-cycle
counts occur in \cite{CachazoGomez2016,CachazoYeatsYusim2019}.
We refine \(h_m\) by the two statistics of Section~\ref{sec:chords}.

\begin{theorem}[Marked intervals]\label{thm:marked}
For even \(m\ge8\), define the formal series \(F(x)=
\sum_{r\ge2,\ r\ {\rm even}}h_r x^r/r\). Then
\begin{equation}\label{eq:composition}
 \Phi_m(z,w)=\sum_{C\in\mc H_m}z^{\tau(C)}w^{\nu(C)}
   =m[x^m]F\bigl(x+(z-1)x^3+(w-1)x^5\bigr).
\end{equation}
Equivalently, with \(r=m-2k-4\ell\), the coefficient of
\((z-1)^k(w-1)^\ell\) is
\begin{equation}\label{eq:marked}
 \frac{m}{r}\binom{r}{k,\ell,m-3k-5\ell}h_r
 \qquad (3k+5\ell\le m),
\end{equation}
and vanishes for the other nonnegative indices.
\end{theorem}

\begin{proof}
Expanding each weight about 1 marks an arbitrary subset of the
occurrences. Unmarked patterns impose no conditions.

\emph{Marked intervals are disjoint.}
For two intervals of length three the possible overlapping start
offsets, after interchanging them if necessary, are 1 and 2.
At offset 2 the shared endpoint is assigned two mates. At offset 1
the chords \(02,13\) close a 4-cycle with \(01,23\) of one fixed colour.
We use \(ij\) for an edge in local coordinates.

For two intervals of length five the offsets are 1 through 4.
At offsets \(2,3,4\) there are conflicting mates at \(3,3,4\),
respectively. At offset 1 the chords \(03,14,25\) close the 6-cycle
\(0,1,4,5,2,3,0\) with a single fixed colour. Both premature cycles
contradict compatibility. Finally, if the five-point interval is
\(0,\ldots,4\), an overlapping three-point interval starts at one of
\(-2,-1,0,1,2,3,4\). One of its endpoints is already assigned a
distance-three chord, incompatible with distance two. The argument uses
cyclic coordinates and includes overlaps across the origin.

\emph{Contraction.}
Treat every unused vertex as a singleton interval. Each of the resulting
\(r\) intervals has odd length and just one vertex still free for \(C\),
its centre. Shrink each interval to this centre, retaining the colours
of the boundary edges. They alternate on the contracted cycle.
For an interval whose first internal edge has colour \(A\), the paths
from the centre to the respective boundary endpoints are
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 \text{length}& C\text{-chords}& A\text{ and chords}& B\text{ and chords}\\ \hline
 1&\varnothing&0&0\\
 3&02&1,0,2&1,2,0\\
 5&03,\ 14&2,3,0,1,4&2,1,4,3,0 .
\end{array}
\]
Interchange the colour names for the other parity. Each path uses all
vertices of the interval. For either fixed colour separately, expansion
therefore subdivides the edges of its matching, while the matching of
free centres is unchanged. Both Hamiltonian requirements hold before
contraction if and only if they hold afterwards. This also applies when
marked intervals abut. For \(r=2\) each contracted union is a parallel
pair. The cases \(3+5=8\) and \(5+5=10\) explain why \(h_2\) matters.

\emph{Labelled placements.}
Mark a boundary of the partition. It has \(m\) possible starting labels,
followed by a word of \(r\) lengths with multiplicities
\(k,\ell,m-3k-5\ell\). Each placement has exactly \(r\) marked
boundaries, even for periodic words. There are \(h_r\) choices on the
contracted cycle. This gives \eqref{eq:marked} and hence
\eqref{eq:composition}.
\end{proof}

\subsection{A check at order 19}
The accepted row count is \(N_m=\Phi_m(0,0)\).
For example \(\Phi_8=12z^2+8zw\) and
\(\Phi_{10}=33+5w^2+30zw+70z^2+10z^3\).
At \(m=16\), equation~\eqref{eq:marked} gives
\begin{align*}
N_{16}
 &=h_{16}-16h_{14}+72h_{12}-48h_{10}-140h_8-16h_6+8h_4\\
 &=198\,144-241\,664+97\,056-7\,104-2\,800-64+8\\
 &=43\,576 .
\end{align*}
For a short independent computation of the \(h_r\)'s, keep two
matchings of \emph{endpoints} of the current alternating paths.
They start at \(A,B\). With more than two free endpoints choose the
least free \(x\). For every free \(y\) other than \(x\) and its two
current mates, add the chord \(xy\). In each endpoint matching replace
the two pairs involving \(x,y\) by a pair joining their other endpoints.
The omitted choices would close a proper component. With two remaining
endpoints the last chord is forced. This is a disjoint recursion over
all completions. Its unrestricted subproblems can be memoized by the
multiset of alternating component sizes, including size two.

\begin{table}[tb]
\centering
\caption{Three compatible matchings on 16 points. A class permits one
global permutation of the colours. Labels fix the first two matchings.
The two columns count different objects.}
\label{tab:census}
\begin{tabular}{@{}llrr@{}}
\toprule
Triangles & Open twins & Labelled rows & Classes\\
\midrule
Present & Absent & \(134\,104\) & \(1\,481\)\\
Present & Present & \(14\,616\) & \(166\)\\
Absent & Present & \(5\,848\) & \(71\)\\
Absent & Absent & \(\mathbf{43\,576}\) & \(\mathbf{498}\)\\
\midrule
Total && \(198\,144\) & \(2\,216\)\\
\bottomrule
\end{tabular}
\end{table}

For each row, ordering the three colours and choosing a starting
vertex gives \(6m\) descriptions. Two descriptions give the same
row precisely when an automorphism takes one frame to the other.
The action on frames is free since the first two colours and the
start determine the whole traversal. A class with automorphism
group \(G\) therefore contributes \(6m/\card G\) different rows.
These groups respect the three colour classes up to global
permutation. Forgetting the factorization could give a different group.

Table~\ref{tab:census} reports the computation. The first two entries
in its last column sum to \(1\,647\), in agreement with the classes
containing a triangle used by Gill and Wanless
\cite[Sec.~2]{GillWanless2020}. For the last row of the table before
the total, the respective numbers of classes of sizes
\(16,24,32,48,96\) are \(2,3,1,79,413\). Their sum is 498 and their
weighted sum is \(43\,576\). Expanding the actual case boards gives
these same disjoint classes. An independent C program visits all
\(15!!=2\,027\,025\) matchings, checks both Hamiltonian conditions,
and tests each of the 171 pairs in every compatible row. A separate
Python program uses the endpoint recursion and compares the minimum
words literally. The \(498\) classes describe partial systems about
one block. They do not count full triple systems.

\subsection{An exact count by the action on colours}\label{sec:orbits}

There is another way to obtain the last column of Table~\ref{tab:census}
which does not list the ordinary rows. It separates the few highly
symmetric cases from the principal term in the asymptotic analysis.
Let \(\mathcal U\subseteq\mc H_m\) be any union of classes, for instance
the admissible rows. Regard a matching also as a permutation of the
vertices. For a vertex permutation \(g\), write \(g.M=gMg^{-1}\).
Let \(D\) be the dihedral group of \(A+B\) and \(D_0\) its subgroup
preserving both colours individually.

\begin{proposition}\label{prop:orbits}
Let \(u\) count pairs \((C,g)\) with \(C\in\mathcal U\),
\(g\in D_0\setminus\{1\}\) and \(g.C=C\). Let \(v\) count the
corresponding pairs with \(g\in D\setminus D_0\).
Finally put
\[
 w=\sum_{h\in D_0}\card{\{g\in S_m:g^3=h,\quad
       gA=Bg,\quad g.B\in\mathcal U\}} .
\]
The number of classes in \(\mathcal U\) is
\[
 \frac{\card{\mathcal U}+u+3v+2w}{6m}.
\]
\end{proposition}
\begin{proof}
Each class contributes exactly \(6m\) to the sum of automorphism
group orders over its rows. Group the summands by the induced
permutation of the colours. To see why conjugate actions contribute
equally, first let all three matchings vary on the labelled vertices.
Permuting colours conjugates their actions. Every ordered Hamiltonian
pair has the same contribution, by relabelling vertices, so equality
persists on fixing \(A,B\).

The action fixing every colour contributes \(\card{\mathcal U}+u\).
Interchanging \(A,B\) while fixing \(C\) contributes \(v\).
For the cycle \(A\mapsto B\mapsto C\mapsto A\), we must have
\(g^3\in D_0\), \(g.A=B\) and \(C=g.B\).
Conversely, given such a cube root, \(g.C=g^3.A=A\).
Both remaining pairs are Hamiltonian as images of \(A+B\).
Thus \(w\) counts exactly the required pairs for one 3-cycle.
The three transpositions and two cycles give the formula.
\end{proof}

For \(u,v\), take the first unmatched vertex, choose its mate and
impose the entire orbit of that edge under \(g\), rejecting conflicts.
For \(w\), build a partial bijection for each \(h\). A choice \(gx=y\)
forces \(g(Ax)=By\) and \(g(hx)=hy\). Every path
\(x\mapsto y\mapsto z\) forces \(gz=hx\). Branch on one unassigned
image only after closing under these implications. No full solution
is lost, and two children at a branch disagree on an image.
The obstruction test is applied to the resulting row.

At \(m=16\) the admissible class count is
\[
 \frac{43\,576+840+3(1\,088)+2(64)}{96}=498.
\]
The calculation separates contributions with multiplicity.
For example, \(840\) counts nonidentity colour-preserving
automorphisms over all admissible rows. An individual row may
contribute several. The artifact compares all six contributions with
a direct change of frame on every compatible row through \(m=18\).
For \(m=20,22,24\) the same calculation gives
\(109\,214\), \(1\,979\,835\) and \(39\,408\,782\) admissible classes.

\subsection{Beyond the finite census}\label{sec:limits}

The marked formula allows an asymptotic question even when no triple
system of the required order exists. Select a row uniformly in
\(\mc H_m\). Put \(a_m\) for the number of admissible classes. All
limits below are along even \(m\).

\begin{theorem}\label{thm:asymptotics}
The two obstructions obey the weighted estimate
\begin{equation}\label{eq:weighted}
 \sum_{i,j\ge0}
 \left| m^j\pr(\tau=i,\nu=j)-\frac{\ee^{-1}}{i!\,j!}\right|
    = O(m^{-1}).
\end{equation}
In particular \(\tau\) tends to a Poisson variable of mean 1 and
\(\pr(\nu>0)=m^{-1}+O(m^{-2})\). Moreover
\begin{align}
 \frac{N_m}{h_m}
  &=\ee^{-1}\left(1-\frac{11}{2m}-\frac{111}{8m^2}
         +O(m^{-3})\right),\label{eq:N}\\
 a_m&=\frac{\pi(m-1)!!}{12\ee\,m^2}
    \left(1-\frac{11}{2m}-\frac{119}{8m^2}+O(m^{-3})\right).
 \label{eq:classes}
\end{align}
Both expansions extend to every fixed order in \(1/m\).
\end{theorem}

\begin{theorem}\label{thm:sym}
For sufficiently large even \(m\), let \(P_h,P_N\) be the probabilities
of a nonidentity symmetry of a uniform compatible and a uniform
admissible row, respectively.
Write \(D_m=m(\ee/m)^{m/4}\exp(\sqrt m/2)\). Then
\[
 P_h\sim \frac{3\ee^{-1/8}}{2\sqrt{2\pi}}D_m,
 \qquad
 P_N\sim \frac{3\ee^{3/8}}{2\sqrt{2\pi}}D_m .
\]
In fact \(6m\,a_m/N_m-1\sim P_N\).
\end{theorem}

The proofs are in Appendices~\ref{app:asymptotics} and
\ref{app:symmetry}. The principal symmetry comes from a reflection
that exchanges two factors. Related actions arise on ordinary chord
diagrams \cite{Khruzin2000} and diagrams of maximal genus
\cite{Krasko2019}. For the nonorientable subclass without either
filter, Kadubovskyi \cite[Propositions~4.4 and 4.14]{Kadubovskyi2015}
already obtained a colour-preserving class count asymptotic to
\(h_{2n}/(2n)\) at \(m=2n\). Here we impose the two filters,
allow all permutations of the three colours and compute the leading
symmetry correction. Dividing the labelled count by \(6m\) would
give a poor exact count at \(m=16\).
\section{Checking the finite refutation}\label{sec:verification}

This section gives the proof of Theorem~\ref{thm:main}. The only
ingredients from Sections~\ref{sec:specification}--\ref{sec:enumeration}
that it uses are the block-to-table reduction and frame construction of
Section~\ref{sec:specification}. In particular, a wrong enumeration of
the admissible rows would not prove the theorem. The front of the
refutation must itself cover every compatible completion.

Figure~\ref{fig:flow} shows where the two independent arguments meet.

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
fact/.style={text=Ink,font=\small},
reason/.style={font=\footnotesize\ttfamily,text=Slate,inner sep=2.5pt},
edge/.style={->,line width=.63pt}]
\node[text=Blue,font=\small\scshape] at (-3.4,.55) {Hypothetical system};
\draw[Blue,line width=.55pt] (-6.08,.29)--(-0.72,.29);
\node[fact] at (-3.4,-0.00) {Perfect block system on 19 points};
\node[fact] at (-3.4,-1.16) {$\exists D:\mathrm{Space},\ \mathrm{Whole}\ D$};
\node[fact] at (-3.4,-2.32) {$\exists G:\mathrm{Table},\ \mathrm{Canon}\ G$};
\draw[edge,Blue] (-5.94,-0.15)--(-5.94,-1.01);
\node[reason] at (-3.4,-0.58) {perfect\_iff\_representable};
\draw[edge,Blue] (-5.94,-1.31)--(-5.94,-2.17);
\node[reason] at (-3.4,-1.74) {Frame.exists\_canon};
\draw[edge,Blue] (-3.4,-2.60) |- (-1.38,-3.07);
\node[text=Rust,font=\small\scshape] at (3.4,.55) {Checked records};
\draw[Rust,line width=.55pt] (0.72,.29)--(6.08,.29);
\node[fact] at (3.4,-0.00) {498 case proofs of \lean{Dead}};
\node[fact] at (3.4,-1.16) {117 front proofs of \lean{PartialDead}};
\node[fact] at (3.4,-2.32) {$\forall G:\mathrm{Table},\ \neg\,\mathrm{Canon}\ G$};
\draw[edge,Rust] (0.86,-0.15)--(0.86,-1.01);
\node[reason] at (3.4,-0.58) {Dead.weaken, reduced\_check};
\draw[edge,Rust] (0.86,-1.31)--(0.86,-2.17);
\node[reason] at (3.4,-1.74) {eliminate, noCanon};
\draw[edge,Rust] (3.4,-2.60) |- (1.38,-3.07);
\node[text=Ink,font=\small\bfseries] at (0,-3.07) {Contradiction};
\end{tikzpicture}
\caption{Logical flow of the exclusion. The left branch translates
a hypothetical block system. On the right, the front uses the case
proofs, its own checked streams and the equality of the root board
with the canonical initial state.}
\label{fig:flow}
\end{figure}

\subsection{The search state}
Use point labels \(1,\ldots,19\) and the outside labels \(1,\ldots,16\).
The 17 initially known blocks are the centre block and the two
alternating matchings. The front search assigns the eight edges of the
third matching. A completed seed leaves \(57-25=32\) triples entirely
outside. At either stage choose an uncovered pivot pair \(i,j\).
Its third point \(k\) must have both \(ik\) and \(jk\) uncovered.
Placing \(ijk\) covers three unordered pairs and writes the third point
at all six ordered pairs.

The interpreter in the author's earlier proof \cite{Goldbach2026} represents a state by
two natural numbers \(T,M\). At position \(s=20i+j\), bit \(s\) of
\(M\) records occupancy, and bits \(5s,\ldots,5s+4\) of \(T\) store the
third point, with zero for unknown. Columns are less than 20, so the
index is injective, and five bits suffice for all entries. Diagonal
pairs are occupied initially. The set of candidates is a 16-bit mask on positions 1 to 16,
formed by complementing the union of the two occupancy rows within that
range. The zero position is never a candidate.

For a proposed triple \(xab\), choose a fourth label \(d\) distinct from
the three. Start at \(a\) in the known table and take steps of alternating
colours
\[
 d,\ x,\ d,\ x,\ d,\ x,\ d .
\]
If the position after step \(3,5\) or \(7\) equals \(b\), the proposed
\(x\)-edge \(ab\) closes a forbidden short walk. The record chooses
which of the three labels plays \(x\) and supplies \(d\). The interpreter
computes the walk. An unknown step yields zero, which is absorbing in
these lookups.

To see the obstruction in a true system, consider the graph for the pair
\(x,d\). The endpoint \(a\) cannot be the deleted third point \(x*d\),
since \(x*a=b\ne d\), and likewise for \(b\). Starting at \(a\)
along the \(d\)-edge, the first arrival at \(b\) in a single 16-cycle
must be after fifteen steps. The frame construction proves the
three inequalities at steps 3, 5 and 7 stored in \lean{Table.long}.

\begin{example}[The first rejection of \lean{dead003}]\label{ex:trace}
The low byte of the record is \texttt{02} in hexadecimal, selecting
\(i=3,j=1\). The first available candidate is \(k=5\).
The next seven bits, in reading order, are \texttt{1001001}.
The initial one signals rejection. The other six bits give \(36\),
which selects \(x=1\), \(d=18\). The table already contains the path
\[
 3\xrightarrow{18}2\xrightarrow{1}17\xrightarrow{18}19
 \xrightarrow{1}4\xrightarrow{18}5.
\]
For instance the middle step uses the distinguished block
\(\{17,18,19\}\). Adding \(\{1,3,5\}\) closes a 6-cycle at \(1,18\).
The reader can recover this example with
\texttt{python scripts/trace.py --case 3}.
\end{example}

\subsection{The survivor argument}\label{sec:survivor}
Write \(G\) for the putative complete table. Its function on natural
numbers preserves the range \(0,\ldots,19\) and satisfies \(G(i,0)=0\).
Symmetry and the off-diagonal pair laws hold on positive labels 1 to 19.
The formal invariants require only the following facts about the two
integers.
\begin{enumerate}
\item \lean{Fits} says that for \(0\le i,j\le19\) the read at \(i,j\)
is zero or agrees with \(G(i,j)\). In particular reading the zero
column always gives zero.
\item \lean{Closed} says that whenever a pair of positive labels \(i,j\)
is clear, \(i\ne j\) and both \((i,G(i,j))\) and \((j,G(i,j))\)
are clear.
\item \lean{Full} says that in an exterior row each clear column
among \(1,\ldots,19\) is exterior. In the front stage \lean{BoundC}
imposes this requirement on row 19 instead.
\end{enumerate}

The suffix interpreter returns the unused part of the stream. Zero
means failure and the required final result is 1. Exhausting recursion
fuel returns zero. At a pivot the scan loop has the following mathematical
description, with \(s\) the candidate mask and \(c\) the input stream.
\begin{quote}\small
If no scan fuel remains, fail. If \(s\) is empty, return \(c\).
Select \(k\) by the lookup in \lean{top}. For a descent, call the
child with the extended state. For a rejection, check the indicated
short walk and return the remaining stream on success. If the result
\(r\) of the action is zero, fail. Otherwise toggle bit \(k\) of \(s\)
and scan again on \(r\) with one less unit of scan fuel.
\end{quote}

\begin{lemma}[Decoder-independent soundness]\label{lem:decoder}
Suppose that the suffix invariants hold for \(G\). For any six total
functions giving the pivot word, the stream after that word, the
descent flag, the stream after descent, the obstruction label and the
stream after rejection, the interpreter returns zero for every stream
and every recursion bound. Pivot coordinates are masked to four bits
and incremented, and the candidate set and obstruction test are fixed.
\end{lemma}
\begin{proof}
Induct on the recursion bound. The base case fails. At a positive bound,
an occupied pivot fails immediately. For a clear pivot the true third
point \(k_*=G(i,j)\) belongs to the candidate mask by \lean{Closed}
and \lean{Full}. Induct on the remaining scan fuel under the invariant
that bit \(k_*\) is present. Zero fuel fails, and the mask cannot be
empty at positive fuel. If the selected index differs from \(k_*\),
either the action fails or toggling its bit preserves the invariant.
If the selected index is \(k_*\), the short-walk test cannot succeed
by \lean{Fits} and \lean{Table.long}. A descent writes the true
entry over zero or the same entry by bitwise union. It marks all six
ordered pairs. Any one of them determines the same true triple, so
\lean{Closed} is preserved. The exterior bound persists because no
occupied pair is cleared. The child fails by the outer induction,
whatever the stream supplied
to it. Both cases give zero.
\end{proof}

Observe that the induction did not need to prove that the bit-index
heuristic always selects the least candidate, or even that a malformed
stream makes progress. The fuel bounds enforce termination. These facts
distinguish soundness from the ability to encode a given tree successfully.
The original \lean{verify_zero} gives the argument for its fixed format.
We abstracted the decoder as \lean{Sts19.Decoder}, proved the general
\lean{run_zero}, and recovered the old interpreter by definitional equality
in \lean{legacy_eq}. The two recodings in Section~\ref{sec:coding}
are further instances. Their acceptance also requires the mask to contain
the precomputed exterior border, which implies \lean{Full}.

\subsection{Fragments and the root}
The earlier stage has two additional exits. One reorders the centres
and exhibits a strictly smaller word as in Section~\ref{sec:frame}.
A missing entry cannot certify an agreement in the compared prefix.
The other exit points into a proved list of dead states. The interpreter
tests equality of \emph{both} integers \(T,M\) with the referenced state.
A wrong index cannot act as a premise. Otherwise the front pivots on
\(19,i\) and uses the same candidate scan. The \lean{Closed} condition
keeps \((19,G(19,i))\) clear and \lean{BoundC} places \(G(19,i)\) in
the exterior candidate range. The original lemma
\lean{prune_zero} proves failure under the front invariants and minimality
of \(G\). The fuel bounds used by the stored records are 10 for a front
fragment, 34 for a case and 16 for a scan. No bound is assumed adequate
for all possible searches.

The certificate contains 498 case records and 117 front records.
Each case proves \lean{Dead}, excluding all compatible tables under
\lean{Fits} and \lean{Closed}. Each front record proves
\lean{PartialDead}, which also assumes minimality and the exterior
bound for row 19. The former implies the latter. The catalogue assembles
these proofs bottom up. The 614 references include 498 cases and 116
nonroot front fragments. Numerical computations in the supplied
records use \lean{decide +kernel}. At the root the catalogue verifies
\(\lean{initRows 16}=\lean{node116}\). This last equality connects
the concrete certificate to the abstract frame.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:bridge} gives a space and its totality proof
from any perfect block system of order 19. The frame theorem gives a
canonical table. Its initial state satisfies the invariants, so the
proved root contradiction excludes it. The entire internal bridge is
the following Lean declaration.
\begin{quote}\small\ttfamily
theorem noPerfectSTS19 (D : Space) (ht : Whole D) : False := by\\
\hspace*{1em}obtain $\langle$G, hG$\rangle$ := Frame.exists\_canon D ht\\
\hspace*{1em}exact noCanon G hG
\end{quote}
The public type in \lean{PerfectSTS19.Main} is
\begin{quote}\small\ttfamily
theorem no\_perfect\_steiner\_triple\_system\_of\_card\_19\\
\hspace*{1em}(V : Type u) (h : Nat.card V = 19) :\\
\hspace*{2em}$\neg\,\exists$ S : SteinerTripleSystem V, S.Perfect
\end{quote}
The specialization to \lean{Fin 19} discharges the cardinality by
simplification. An equivalent corollary exhibits some disconnected
pair graph for every system on such a type.
\end{proof}
\section{Which obstruction should a certificate record?}\label{sec:coding}

In the archived proof a rejected candidate carries one short-cycle
witness. Often there are several choices. A change of witness leaves
the current state and all later decisions intact. This permits separate
optimization of the action alphabet on a \emph{fixed} search forest.

\subsection{The finite coding problem}
Keep the 498 case trees with their pivots, candidate order and
descend-or-reject decisions. Leave the front unchanged. Charge seven
bits per pivot and one end marker per case. For all other actions
use one state-independent binary prefix code. The alphabet consists
of descent and 57 rejection labels
\[
 w=19o+d-1,\qquad 0\le o\le2,\quad 1\le d\le19.
\]
The orientations take \((x,a,b)\) in order as \((i,j,k)\),
\((j,i,k)\) or \((k,i,j)\). The original six-bit witness field also
permits seven redundant values. Let \(S_r\) be the set of labels
passing the short-walk test at rejection site \(r\). For descent length
\(b\) and positive label lengths \(\ell_w\), the minimum cost is
\begin{equation}\label{eq:objective}
  7(757\,602)+498+757\,104b+\sum_r \min_{w\in S_r}\ell_w .
\end{equation}
The data consist of \(2\,037\,386\) sites with \(47\,378\) distinct
nonempty sets. Every label occurs as the only option at some site.
Two programs reconstructed each set, one by inverting the last step
of a walk, the other by testing its forward stopping positions.

\begin{theorem}[Case records]\label{thm:coding}
On the 498 fixed case trees, the minimum of \eqref{eq:objective}
over binary prefix codes is \(17\,370\,718\) bits. The next assignment
of lengths costs \(17\,371\,059\) bits, a gap of \(341\). With all
lengths at most seven, the corresponding values are \(17\,682\,430\)
and \(17\,683\,544\), a gap of \(1\,114\). In each problem the
minimizing length of every symbol is unique. All costs exclude
shared decoding tables.
\end{theorem}

This is a finite instance of one-shot variable-length source coding
\cite[Sec.~IV-A]{LiElGamal2018}. Give sites equal mass, count descent
as a forced output and require zero distortion, with distortion one
for an illegal output and zero otherwise. Minimum-entropy set cover
\cite{HalperinKarp2005,CardinalEtAl2008} has the same freedom of
assignment with a different objective. We give two certificates of the
optimum. One explains which simple heuristic succeeds on this instance.
The other, in Appendix~\ref{app:prices}, proves the sharp bounds from
a smaller collection of statistics. Appendix~\ref{app:measuring} gives
its connection to the actual proof streams.

\subsection{A nested sequence of maximum covers}
Write \(C(U)=\card{\{r:S_r\cap U\ne\varnothing\}}\). For a fixed
multiset of lengths \(d_1\le\cdots\le d_{57}\), put the rejection
labels in an order \(w_1,\ldots,w_{57}\) and let \(U_k\) be the
first \(k\). The rejection contribution in \eqref{eq:objective} is
\begin{equation}\label{eq:profiles}
 d_{57} C(U_{57})-\sum_{k=1}^{56}(d_{k+1}-d_k) C(U_k).
\end{equation}
Indeed a site first covered at position \(i\) contributes exactly
\(d_i\) after cancellation. Consequently, if \(U_k\) maximizes
coverage among all \(k\)-sets for every \(k\), the same order is
optimal for \emph{every} length profile. The converse also holds if
incomplete prefix codes are allowed. Put a single unit jump after
\(k\) in the lengths, taking the shorter length large enough to realize
all words. Optimality forces the \(k\)-th prefix to maximize \(C\).

This is a special case of ranking by submodular functions
\cite{ZhangEtAl2022}. A common maximizing order gives an exact
incremental solution \cite{BernsteinEtAl2022}. Equivalently, the
successive coverage increments majorize all legal frequency vectors.
The \(k\) largest frequencies of any assignment sum to at most the
maximum coverage of a \(k\)-set. Assigning each site to its first
eligible label in a nested chain attains every bound. See also the
discussion of nested covers in \cite{KEDEHub} and the use of
majorization for code lengths in \cite{CicaleseVaccaro2004}.
\lean{Pricing.Coverage.optimal} formalizes the sufficient direction
using the sets of labels below successive length thresholds.

\begin{theorem}[Simultaneous optimality]\label{thm:nested}
On the archived forest exactly one order maximizes coverage at every
prefix size. It is obtained by taking the label of largest marginal
gain, breaking ties by smaller label. Assign each site to its first
eligible label in this order. This is the unique pair of an order and
a legal assignment minimizing cost simultaneously for every sorted
nonnegative integer price profile on the rejection labels.
\end{theorem}

\begin{proof}
Appendix~\ref{app:coverage} checks all maxima. At size 14 there
are two. The greedy prefix ends in label 38 and the other set
replaces 38 by 45. Both cover \(1\,516\,654\) sites. The unique
maximizer at size 15 omits 45, so only the first choice extends.
All other prefix sets are forced. Since each chosen extension
attains the global maximum, it maximizes marginal gain too.

For any fixed assignment replace \(C(U_k)\) in \eqref{eq:profiles}
by the number of sites \emph{assigned} to labels in \(U_k\). This
gives the exact cost by the same telescoping argument. The assigned
count is bounded by coverage, with equality at every prefix for
first choice. Conversely, put price six on the first \(k\) labels
and seven on the rest. The cost is seven times the number of sites
less the assigned count. These profiles even admit prefix codes
reserving a six-bit word for descent. A simultaneous minimizer must
therefore attain every maximum. Its order is forced, and at every
prefix the assigned sites are a subset of the covered sites with the
same cardinality. Equality of these sets forces first choice at
each site.
\end{proof}

The quantifier over price profiles matters. For one code, several
eligible witnesses may share a length. A second computation checked
the maxima by strict exchanges. After removing covered sites and
settled labels, omitting a label loses at least its exclusive
count, and adding it gains at most its total incidence.
These comparisons left at most six undecided labels per nontrivial
size and 139 candidates in all. Enumeration gave the same maxima.

\subsection{The two optimal depth profiles}
For the rejection labels in greedy order, give label \(i\) weight
\(C(U_i)-C(U_{i-1})\). Include descent with its fixed frequency.
The preceding argument reduces optimization to ordinary binary
prefix coding on these 58 weights. In particular the greedy assignment
followed by Huffman coding \cite{Huffman1952} attains the unrestricted
minimum. Greedy coverage alone would give no such guarantee without
the prefix checks.

Here is a short way to check both minima with exact integer arithmetic.
Use a full binary tree, since removing a unary node shortens positive
weight. Sort the weights in decreasing order and assign them to leaves
in increasing depth by the exchange inequality. Let \(W_i\) be the
weight remaining after the first \(i\) leaves. At one level let \(s\)
be the number of nodes and \(d\) the remaining depth allowance. The
minimum additional cost obeys
\[
 F(i,s,d)=\min_{0\le q<s}
 \big\{ W_{i+q}+F(i+q,2(s-q),d-1)\big\}.
\]
The boundary \(i+s=58\) costs zero. Other states with \(d=0\), too
many nodes or insufficient remaining capacity cost infinity. This
partitions the trees according to the number \(q\) of leaves at the
current depth. At the root take \(i=0,s=1\) and \(d=7\) or \(57\),
the latter sufficient for every full binary tree with 58 leaves.

\begin{table}[tb]
\centering\small
\caption{Solutions of the depth recurrence including pivots and markers.
The last column gives the cost of the second-best full tree shape,
where a shape specifies only leaf counts at each depth.}
\label{tab:depth}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Depth limit & \multicolumn{8}{c}{Leaves at depths 1 through 8} & Bits & Next shape \\
\midrule
Seven &0&1&0&3&6&0&48&0&\(17\,682\,430\)&\(17\,731\,340\)\\
Unrestricted &0&1&0&7&2&0&16&32&\(17\,370\,718\)&\(17\,371\,774\)\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:depth} follows by retaining the two least values with
distinct depth profiles at each state. Both optimum profiles are unique.
Descent has the largest weight, exceeding even \(C(U_1)=198\,363\),
so must occupy the two-bit word. In the unrestricted profile the
positive jumps in \eqref{eq:profiles} are at \(7,9,25\). Each maximum
cover at those sizes is unique. Thus the lengths are fixed label by
label. Neither the bit patterns nor all choices between equal-length
witnesses are forced. Appendix~\ref{app:prices} proves both exact gaps
and gives a second proof of both minima.

\subsection{An executable code}
Put
\[
 G=\{16,17,18,35,36,37,56\},\quad H=G\cup\{54,55\},
 \quad T=H\cup\{38,\ldots,53\}.
\]
These are \(U_7,U_9,U_{25}\). Read all fields least significant bit
first. The descent word is \(00\). For rejection use the following
integers in the indicated widths, in matching order on each row.
\[
\begin{array}{lrr}
 \text{label }w&\text{integer}&\text{bits}\\ \hline
 16,17,18,35,36,37,56&1,2,5,6,9,10,13&4\\
 54,55&14,30&5\\
 38,\ldots,53&3+8(w-38)&7\\
 0,\ldots,15&7+8w&8\\
 19,\ldots,34&7+8(w-3)&8
\end{array}
\]
The low pair distinguishes descent, the central labels and the
longer words. Within the last group the next bit selects seven or
eight bits. An eight-bit lookahead indexes a ten-bit entry containing
\(w+64\ell_w\). The kernel checks prefix freedom and the table for each possible
continuation in \lean{Pricing.Code.recognition}. An exterior pivot
\(i>j\) has rank \(\binom{i-1}{2}+j-1\) from 0 to 119 and lookup
byte \((i-1)+16(j-1)\). The two shared tables cost
\(120\cdot8+256\cdot10=3\,520\) bits. Both code variants instantiate
Lemma~\ref{lem:decoder}. A wrong table can spoil acceptance, but
cannot compromise soundness.
\section{Experiments and reproducibility}\label{sec:experiments}

\subsection{Regeneration and tree choice}
We reconstructed the writer in C11 and Python after consulting the
original experiment programs and archive. The search policies and
historical layout follow that computation. The rewrite needs no old
binary, seed list or experiment log. It reconstructed all 56 generated
Lean files byte for byte against the pinned Git blobs, including the
seven front files and the catalogue. A separate Python replay follows
the references, reconstructs every board and checks the individual
witnesses. This replay rejects a repeated colour, an out-of-range
reference, a non-improving lexicographic target, an occupied pivot and
trailing data.

At each uncovered pair let \(k\) be the number of admissible children
and \(f\) the number of direct rejections. The original local cost is
\(8+k+7f\). A greedy control minimizes \(k\) and then the cost. The two
lookahead searches admit pairs whose \(k\) is at most the minimum plus
a slack of zero or one. They rank candidates using the counts of small
remaining domains, evaluate up to ten choices by bounded greedy searches,
then apply the same heuristic recursively at the chosen pivot. If an empty domain is
available, they use the cheapest one. Early termination of a trial
affects the chosen pivot only. All required alternatives of the pivot
actually used must be certified. Exact scores, tie rules and trial counts
are given in the accompanying guide and case ledgers. The source
deposit includes the selected Lean records and the Python replay.
The C programs used to generate the original timing observations
are outside the deposit.

\begin{table}[tb]
\centering
\caption{Case data only. Search times are medians over three rounds.
The selected strategy takes the shorter slack record separately for each
row. Its time is the median of the per-round sums for the two searches.
The last two rows encode those same trees.}
\label{tab:strategy}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Strategy & Pivots & Depth & Bits & Wall (s) & CPU (s)\\
\midrule
Greedy & \(1\,134\,591\)&16&\(31\,086\,572\)&2.413&1.906\\
Slack zero & \(793\,848\)&15&\(22\,399\,431\)&22.559&18.281\\
Slack one & \(760\,587\)&14&\(21\,134\,789\)&55.700&42.250\\
Selected & \(757\,602\)&15&\(21\,080\,120\)&77.504&60.516\\
Seven-bit limit & \(757\,602\)&15&\(17\,682\,430\)&\multicolumn{2}{c}{same search}\\
Optimal code & \(757\,602\)&15&\(17\,370\,718\)&\multicolumn{2}{c}{same search}\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\footnotesize},
greedy/.style={Rust,line width=1pt,dash pattern=on 4pt off 1.65pt},
selected/.style={Blue,line width=1.1pt},
compact/.style={Teal,line width=1.1pt,dash pattern=on 1.5pt off 1.25pt}]
\draw[Pale,line width=.4pt] (0,0.0000)--(11.7,0.0000) node[left,pos=0,text=Ink] {20};
\draw[Pale,line width=.4pt] (0,0.7407)--(11.7,0.7407) node[left,pos=0,text=Ink] {40};
\draw[Pale,line width=.4pt] (0,1.4815)--(11.7,1.4815) node[left,pos=0,text=Ink] {60};
\draw[Pale,line width=.4pt] (0,2.2222)--(11.7,2.2222) node[left,pos=0,text=Ink] {80};
\draw[Pale,line width=.4pt] (0,2.9630)--(11.7,2.9630) node[left,pos=0,text=Ink] {100};
\draw[Pale,line width=.4pt] (0,3.7037)--(11.7,3.7037) node[left,pos=0,text=Ink] {120};
\draw[Pale,line width=.4pt] (0,4.4444)--(11.7,4.4444) node[left,pos=0,text=Ink] {140};
\draw[Slate,line width=.4pt] (0.000,0)--++(0,-.09)node[below,text=Ink] {0};
\draw[Slate,line width=.4pt] (2.340,0)--++(0,-.09)node[below,text=Ink] {20};
\draw[Slate,line width=.4pt] (4.680,0)--++(0,-.09)node[below,text=Ink] {40};
\draw[Slate,line width=.4pt] (7.020,0)--++(0,-.09)node[below,text=Ink] {60};
\draw[Slate,line width=.4pt] (9.360,0)--++(0,-.09)node[below,text=Ink] {80};
\draw[Slate,line width=.4pt] (11.700,0)--++(0,-.09)node[below,text=Ink] {100};
\node[rotate=90,font=\small] at (-1.08,2.25) {Case length (kbit)};
\node[font=\small] at (5.85,-.84) {Percentile of the 498 case lengths};
\draw[greedy] plot coordinates {(0.0000,0.4885) (0.0235,0.4993) (0.0471,0.5421) (0.0706,0.5536) (0.0942,0.5567) (0.1177,0.5574) (0.1412,0.6107) (0.1648,0.6176) (0.1883,0.6261) (0.2119,0.6330) (0.2354,0.6501) (0.2590,0.6658) (0.2825,0.6691) (0.3060,0.6881) (0.3296,0.7099) (0.3531,0.7250) (0.3767,0.7349) (0.4002,0.7435) (0.4237,0.7457) (0.4473,0.7562) (0.4708,0.7681) (0.4944,0.7786) (0.5179,0.7906) (0.5414,0.7954) (0.5650,0.7959) (0.5885,0.7994) (0.6121,0.8015) (0.6356,0.8023) (0.6592,0.8051) (0.6827,0.8065) (0.7062,0.8148) (0.7298,0.8173) (0.7533,0.8199) (0.7769,0.8254) (0.8004,0.8306) (0.8239,0.8313) (0.8475,0.8332) (0.8710,0.8347) (0.8946,0.8476) (0.9181,0.8514) (0.9416,0.8517) (0.9652,0.8528) (0.9887,0.8549) (1.0123,0.8549) (1.0358,0.8621) (1.0594,0.8740) (1.0829,0.8744) (1.1064,0.8758) (1.1300,0.8784) (1.1535,0.8855) (1.1771,0.8919) (1.2006,0.8942) (1.2241,0.9029) (1.2477,0.9213) (1.2712,0.9217) (1.2948,0.9236) (1.3183,0.9271) (1.3419,0.9362) (1.3654,0.9427) (1.3889,0.9452) (1.4125,0.9489) (1.4360,0.9506) (1.4596,0.9513) (1.4831,0.9525) (1.5066,0.9554) (1.5302,0.9567) (1.5537,0.9573) (1.5773,0.9581) (1.6008,0.9628) (1.6243,0.9651) (1.6479,0.9676) (1.6714,0.9763) (1.6950,0.9806) (1.7185,0.9836) (1.7421,0.9875) (1.7656,0.9886) (1.7891,0.9910) (1.8127,0.9994) (1.8362,1.0007) (1.8598,1.0054) (1.8833,1.0065) (1.9068,1.0108) (1.9304,1.0115) (1.9539,1.0150) (1.9775,1.0160) (2.0010,1.0204) (2.0245,1.0214) (2.0481,1.0249) (2.0716,1.0255) (2.0952,1.0263) (2.1187,1.0268) (2.1423,1.0319) (2.1658,1.0334) (2.1893,1.0353) (2.2129,1.0375) (2.2364,1.0377) (2.2600,1.0390) (2.2835,1.0498) (2.3070,1.0502) (2.3306,1.0503) (2.3541,1.0527) (2.3777,1.0576) (2.4012,1.0614) (2.4247,1.0726) (2.4483,1.0743) (2.4718,1.0746) (2.4954,1.0827) (2.5189,1.0828) (2.5425,1.0874) (2.5660,1.0875) (2.5895,1.0910) (2.6131,1.0924) (2.6366,1.0940) (2.6602,1.0990) (2.6837,1.1003) (2.7072,1.1016) (2.7308,1.1024) (2.7543,1.1087) (2.7779,1.1087) (2.8014,1.1131) (2.8249,1.1161) (2.8485,1.1180) (2.8720,1.1226) (2.8956,1.1316) (2.9191,1.1375) (2.9427,1.1379) (2.9662,1.1384) (2.9897,1.1395) (3.0133,1.1407) (3.0368,1.1409) (3.0604,1.1410) (3.0839,1.1428) (3.1074,1.1495) (3.1310,1.1519) (3.1545,1.1551) (3.1781,1.1571) (3.2016,1.1581) (3.2252,1.1596) (3.2487,1.1637) (3.2722,1.1651) (3.2958,1.1660) (3.3193,1.1746) (3.3429,1.1810) (3.3664,1.1829) (3.3899,1.1927) (3.4135,1.1969) (3.4370,1.2009) (3.4606,1.2019) (3.4841,1.2061) (3.5076,1.2071) (3.5312,1.2083) (3.5547,1.2101) (3.5783,1.2127) (3.6018,1.2156) (3.6254,1.2198) (3.6489,1.2256) (3.6724,1.2273) (3.6960,1.2284) (3.7195,1.2289) (3.7431,1.2319) (3.7666,1.2326) (3.7901,1.2349) (3.8137,1.2450) (3.8372,1.2527) (3.8608,1.2557) (3.8843,1.2579) (3.9078,1.2657) (3.9314,1.2684) (3.9549,1.2703) (3.9785,1.2729) (4.0020,1.2787) (4.0256,1.2806) (4.0491,1.2833) (4.0726,1.2840) (4.0962,1.2847) (4.1197,1.2854) (4.1433,1.2894) (4.1668,1.2923) (4.1903,1.2939) (4.2139,1.2942) (4.2374,1.2957) (4.2610,1.3007) (4.2845,1.3024) (4.3080,1.3025) (4.3316,1.3156) (4.3551,1.3183) (4.3787,1.3190) (4.4022,1.3219) (4.4258,1.3247) (4.4493,1.3303) (4.4728,1.3334) (4.4964,1.3373) (4.5199,1.3376) (4.5435,1.3410) (4.5670,1.3456) (4.5905,1.3457) (4.6141,1.3491) (4.6376,1.3511) (4.6612,1.3543) (4.6847,1.3546) (4.7082,1.3558) (4.7318,1.3573) (4.7553,1.3579) (4.7789,1.3603) (4.8024,1.3617) (4.8260,1.3627) (4.8495,1.3657) (4.8730,1.3714) (4.8966,1.3756) (4.9201,1.3763) (4.9437,1.3811) (4.9672,1.3839) (4.9907,1.3843) (5.0143,1.3896) (5.0378,1.3938) (5.0614,1.3956) (5.0849,1.3975) (5.1085,1.3980) (5.1320,1.3988) (5.1555,1.3993) (5.1791,1.4058) (5.2026,1.4132) (5.2262,1.4158) (5.2497,1.4170) (5.2732,1.4186) (5.2968,1.4212) (5.3203,1.4247) (5.3439,1.4261) (5.3674,1.4344) (5.3909,1.4358) (5.4145,1.4391) (5.4380,1.4410) (5.4616,1.4440) (5.4851,1.4443) (5.5087,1.4460) (5.5322,1.4481) (5.5557,1.4551) (5.5793,1.4587) (5.6028,1.4589) (5.6264,1.4600) (5.6499,1.4620) (5.6734,1.4665) (5.6970,1.4743) (5.7205,1.4795) (5.7441,1.4817) (5.7676,1.4819) (5.7911,1.4874) (5.8147,1.4894) (5.8382,1.4938) (5.8618,1.4950) (5.8853,1.4954) (5.9089,1.5028) (5.9324,1.5042) (5.9559,1.5068) (5.9795,1.5106) (6.0030,1.5122) (6.0266,1.5139) (6.0501,1.5170) (6.0736,1.5237) (6.0972,1.5360) (6.1207,1.5393) (6.1443,1.5397) (6.1678,1.5398) (6.1913,1.5402) (6.2149,1.5430) (6.2384,1.5466) (6.2620,1.5487) (6.2855,1.5503) (6.3091,1.5513) (6.3326,1.5541) (6.3561,1.5550) (6.3797,1.5731) (6.4032,1.5812) (6.4268,1.5834) (6.4503,1.5851) (6.4738,1.5950) (6.4974,1.6030) (6.5209,1.6047) (6.5445,1.6114) (6.5680,1.6159) (6.5915,1.6229) (6.6151,1.6240) (6.6386,1.6248) (6.6622,1.6252) (6.6857,1.6267) (6.7093,1.6296) (6.7328,1.6344) (6.7563,1.6367) (6.7799,1.6427) (6.8034,1.6476) (6.8270,1.6499) (6.8505,1.6520) (6.8740,1.6583) (6.8976,1.6650) (6.9211,1.6660) (6.9447,1.6666) (6.9682,1.6683) (6.9918,1.6704) (7.0153,1.6761) (7.0388,1.6829) (7.0624,1.6899) (7.0859,1.6912) (7.1095,1.6947) (7.1330,1.6973) (7.1565,1.6991) (7.1801,1.6991) (7.2036,1.7006) (7.2272,1.7047) (7.2507,1.7064) (7.2742,1.7066) (7.2978,1.7083) (7.3213,1.7087) (7.3449,1.7088) (7.3684,1.7099) (7.3920,1.7106) (7.4155,1.7129) (7.4390,1.7137) (7.4626,1.7142) (7.4861,1.7235) (7.5097,1.7261) (7.5332,1.7293) (7.5567,1.7383) (7.5803,1.7413) (7.6038,1.7436) (7.6274,1.7444) (7.6509,1.7464) (7.6744,1.7524) (7.6980,1.7576) (7.7215,1.7617) (7.7451,1.7618) (7.7686,1.7643) (7.7922,1.7651) (7.8157,1.7651) (7.8392,1.7657) (7.8628,1.7680) (7.8863,1.7681) (7.9099,1.7744) (7.9334,1.7773) (7.9569,1.7781) (7.9805,1.7783) (8.0040,1.7786) (8.0276,1.7790) (8.0511,1.7828) (8.0746,1.7939) (8.0982,1.7967) (8.1217,1.7971) (8.1453,1.7995) (8.1688,1.7996) (8.1924,1.8037) (8.2159,1.8070) (8.2394,1.8123) (8.2630,1.8131) (8.2865,1.8191) (8.3101,1.8321) (8.3336,1.8410) (8.3571,1.8421) (8.3807,1.8457) (8.4042,1.8513) (8.4278,1.8557) (8.4513,1.8627) (8.4748,1.8646) (8.4984,1.8686) (8.5219,1.8686) (8.5455,1.8697) (8.5690,1.8701) (8.5926,1.8770) (8.6161,1.8826) (8.6396,1.8921) (8.6632,1.8936) (8.6867,1.8959) (8.7103,1.8985) (8.7338,1.8985) (8.7573,1.9233) (8.7809,1.9248) (8.8044,1.9258) (8.8280,1.9279) (8.8515,1.9327) (8.8751,1.9337) (8.8986,1.9378) (8.9221,1.9445) (8.9457,1.9478) (8.9692,1.9539) (8.9928,1.9599) (9.0163,1.9614) (9.0398,1.9641) (9.0634,1.9683) (9.0869,1.9769) (9.1105,1.9771) (9.1340,1.9800) (9.1575,1.9830) (9.1811,1.9842) (9.2046,1.9855) (9.2282,1.9966) (9.2517,1.9979) (9.2753,2.0011) (9.2988,2.0078) (9.3223,2.0139) (9.3459,2.0150) (9.3694,2.0186) (9.3930,2.0215) (9.4165,2.0394) (9.4400,2.0400) (9.4636,2.0409) (9.4871,2.0421) (9.5107,2.0464) (9.5342,2.0485) (9.5577,2.0493) (9.5813,2.0525) (9.6048,2.0707) (9.6284,2.0719) (9.6519,2.0756) (9.6755,2.0757) (9.6990,2.0794) (9.7225,2.0820) (9.7461,2.0994) (9.7696,2.1030) (9.7932,2.1048) (9.8167,2.1080) (9.8402,2.1092) (9.8638,2.1140) (9.8873,2.1314) (9.9109,2.1350) (9.9344,2.1379) (9.9579,2.1417) (9.9815,2.1484) (10.0050,2.1584) (10.0286,2.1587) (10.0521,2.1707) (10.0757,2.1869) (10.0992,2.1883) (10.1227,2.1909) (10.1463,2.1937) (10.1698,2.2125) (10.1934,2.2184) (10.2169,2.2280) (10.2404,2.2284) (10.2640,2.2507) (10.2875,2.2532) (10.3111,2.2666) (10.3346,2.2767) (10.3581,2.2813) (10.3817,2.2825) (10.4052,2.3047) (10.4288,2.3079) (10.4523,2.3268) (10.4759,2.3342) (10.4994,2.3435) (10.5229,2.3496) (10.5465,2.3526) (10.5700,2.3701) (10.5936,2.3831) (10.6171,2.3879) (10.6406,2.3879) (10.6642,2.3896) (10.6877,2.3976) (10.7113,2.4057) (10.7348,2.4161) (10.7584,2.4253) (10.7819,2.4351) (10.8054,2.4425) (10.8290,2.4480) (10.8525,2.4636) (10.8761,2.4673) (10.8996,2.4946) (10.9231,2.4950) (10.9467,2.4959) (10.9702,2.5037) (10.9938,2.5262) (11.0173,2.5306) (11.0408,2.5358) (11.0644,2.5623) (11.0879,2.5835) (11.1115,2.5872) (11.1350,2.5895) (11.1586,2.6020) (11.1821,2.6276) (11.2056,2.6357) (11.2292,2.6383) (11.2527,2.6616) (11.2763,2.7181) (11.2998,2.7266) (11.3233,2.7521) (11.3469,2.8360) (11.3704,2.8832) (11.3940,2.8989) (11.4175,2.9113) (11.4410,2.9189) (11.4646,2.9321) (11.4881,2.9471) (11.5117,3.0686) (11.5352,3.2328) (11.5588,3.2340) (11.5823,3.3569) (11.6058,3.4319) (11.6294,3.4607) (11.6529,3.7091) (11.6765,3.7516) (11.7000,4.0517)};
\draw[greedy] (.40,4.020)--(1.24,4.020) node[right,text=Ink] {Greedy};
\draw[selected] plot coordinates {(0.0000,0.1648) (0.0235,0.1838) (0.0471,0.1864) (0.0706,0.1896) (0.0942,0.2138) (0.1177,0.2209) (0.1412,0.2262) (0.1648,0.2600) (0.1883,0.2637) (0.2119,0.2700) (0.2354,0.2708) (0.2590,0.2791) (0.2825,0.2813) (0.3060,0.2870) (0.3296,0.2896) (0.3531,0.2934) (0.3767,0.2947) (0.4002,0.2972) (0.4237,0.3014) (0.4473,0.3050) (0.4708,0.3076) (0.4944,0.3111) (0.5179,0.3131) (0.5414,0.3225) (0.5650,0.3254) (0.5885,0.3323) (0.6121,0.3332) (0.6356,0.3356) (0.6592,0.3411) (0.6827,0.3431) (0.7062,0.3465) (0.7298,0.3561) (0.7533,0.3566) (0.7769,0.3596) (0.8004,0.3616) (0.8239,0.3632) (0.8475,0.3658) (0.8710,0.3659) (0.8946,0.3694) (0.9181,0.3700) (0.9416,0.3746) (0.9652,0.3793) (0.9887,0.3814) (1.0123,0.3926) (1.0358,0.3928) (1.0594,0.3965) (1.0829,0.4013) (1.1064,0.4029) (1.1300,0.4033) (1.1535,0.4039) (1.1771,0.4044) (1.2006,0.4048) (1.2241,0.4079) (1.2477,0.4079) (1.2712,0.4099) (1.2948,0.4140) (1.3183,0.4151) (1.3419,0.4159) (1.3654,0.4220) (1.3889,0.4263) (1.4125,0.4279) (1.4360,0.4288) (1.4596,0.4344) (1.4831,0.4400) (1.5066,0.4461) (1.5302,0.4464) (1.5537,0.4468) (1.5773,0.4490) (1.6008,0.4497) (1.6243,0.4537) (1.6479,0.4578) (1.6714,0.4601) (1.6950,0.4618) (1.7185,0.4630) (1.7421,0.4640) (1.7656,0.4652) (1.7891,0.4653) (1.8127,0.4666) (1.8362,0.4670) (1.8598,0.4670) (1.8833,0.4703) (1.9068,0.4823) (1.9304,0.4823) (1.9539,0.4847) (1.9775,0.4862) (2.0010,0.4868) (2.0245,0.4904) (2.0481,0.4906) (2.0716,0.4916) (2.0952,0.4924) (2.1187,0.4944) (2.1423,0.4950) (2.1658,0.5000) (2.1893,0.5015) (2.2129,0.5025) (2.2364,0.5027) (2.2600,0.5076) (2.2835,0.5098) (2.3070,0.5144) (2.3306,0.5146) (2.3541,0.5155) (2.3777,0.5169) (2.4012,0.5181) (2.4247,0.5189) (2.4483,0.5244) (2.4718,0.5266) (2.4954,0.5294) (2.5189,0.5302) (2.5425,0.5318) (2.5660,0.5326) (2.5895,0.5350) (2.6131,0.5361) (2.6366,0.5387) (2.6602,0.5391) (2.6837,0.5487) (2.7072,0.5501) (2.7308,0.5538) (2.7543,0.5567) (2.7779,0.5623) (2.8014,0.5627) (2.8249,0.5633) (2.8485,0.5646) (2.8720,0.5663) (2.8956,0.5663) (2.9191,0.5674) (2.9427,0.5701) (2.9662,0.5778) (2.9897,0.5784) (3.0133,0.5793) (3.0368,0.5804) (3.0604,0.5815) (3.0839,0.5853) (3.1074,0.5861) (3.1310,0.5878) (3.1545,0.5893) (3.1781,0.5920) (3.2016,0.5933) (3.2252,0.5933) (3.2487,0.5954) (3.2722,0.5966) (3.2958,0.5969) (3.3193,0.5974) (3.3429,0.5994) (3.3664,0.5994) (3.3899,0.6011) (3.4135,0.6016) (3.4370,0.6037) (3.4606,0.6060) (3.4841,0.6067) (3.5076,0.6077) (3.5312,0.6081) (3.5547,0.6110) (3.5783,0.6114) (3.6018,0.6121) (3.6254,0.6126) (3.6489,0.6126) (3.6724,0.6174) (3.6960,0.6216) (3.7195,0.6232) (3.7431,0.6240) (3.7666,0.6240) (3.7901,0.6241) (3.8137,0.6244) (3.8372,0.6272) (3.8608,0.6288) (3.8843,0.6292) (3.9078,0.6293) (3.9314,0.6329) (3.9549,0.6340) (3.9785,0.6341) (4.0020,0.6354) (4.0256,0.6383) (4.0491,0.6393) (4.0726,0.6429) (4.0962,0.6476) (4.1197,0.6485) (4.1433,0.6497) (4.1668,0.6498) (4.1903,0.6587) (4.2139,0.6591) (4.2374,0.6596) (4.2610,0.6598) (4.2845,0.6641) (4.3080,0.6650) (4.3316,0.6679) (4.3551,0.6694) (4.3787,0.6706) (4.4022,0.6713) (4.4258,0.6732) (4.4493,0.6733) (4.4728,0.6744) (4.4964,0.6751) (4.5199,0.6789) (4.5435,0.6798) (4.5670,0.6800) (4.5905,0.6813) (4.6141,0.6816) (4.6376,0.6817) (4.6612,0.6839) (4.6847,0.6840) (4.7082,0.6864) (4.7318,0.6906) (4.7553,0.6907) (4.7789,0.6958) (4.8024,0.6966) (4.8260,0.6966) (4.8495,0.6985) (4.8730,0.6989) (4.8966,0.6997) (4.9201,0.7007) (4.9437,0.7017) (4.9672,0.7027) (4.9907,0.7050) (5.0143,0.7081) (5.0378,0.7114) (5.0614,0.7119) (5.0849,0.7154) (5.1085,0.7176) (5.1320,0.7197) (5.1555,0.7206) (5.1791,0.7216) (5.2026,0.7222) (5.2262,0.7229) (5.2497,0.7279) (5.2732,0.7281) (5.2968,0.7293) (5.3203,0.7297) (5.3439,0.7314) (5.3674,0.7314) (5.3909,0.7339) (5.4145,0.7384) (5.4380,0.7388) (5.4616,0.7413) (5.4851,0.7466) (5.5087,0.7487) (5.5322,0.7510) (5.5557,0.7547) (5.5793,0.7567) (5.6028,0.7569) (5.6264,0.7620) (5.6499,0.7630) (5.6734,0.7649) (5.6970,0.7677) (5.7205,0.7696) (5.7441,0.7696) (5.7676,0.7707) (5.7911,0.7722) (5.8147,0.7725) (5.8382,0.7732) (5.8618,0.7753) (5.8853,0.7775) (5.9089,0.7797) (5.9324,0.7817) (5.9559,0.7823) (5.9795,0.7827) (6.0030,0.7830) (6.0266,0.7859) (6.0501,0.7886) (6.0736,0.7897) (6.0972,0.7947) (6.1207,0.7957) (6.1443,0.7986) (6.1678,0.8061) (6.1913,0.8084) (6.2149,0.8119) (6.2384,0.8137) (6.2620,0.8231) (6.2855,0.8241) (6.3091,0.8245) (6.3326,0.8250) (6.3561,0.8337) (6.3797,0.8344) (6.4032,0.8378) (6.4268,0.8403) (6.4503,0.8426) (6.4738,0.8428) (6.4974,0.8454) (6.5209,0.8460) (6.5445,0.8463) (6.5680,0.8494) (6.5915,0.8513) (6.6151,0.8526) (6.6386,0.8534) (6.6622,0.8539) (6.6857,0.8555) (6.7093,0.8575) (6.7328,0.8581) (6.7563,0.8609) (6.7799,0.8609) (6.8034,0.8631) (6.8270,0.8643) (6.8505,0.8653) (6.8740,0.8659) (6.8976,0.8659) (6.9211,0.8666) (6.9447,0.8669) (6.9682,0.8679) (6.9918,0.8691) (7.0153,0.8698) (7.0388,0.8721) (7.0624,0.8724) (7.0859,0.8727) (7.1095,0.8738) (7.1330,0.8764) (7.1565,0.8767) (7.1801,0.8782) (7.2036,0.8794) (7.2272,0.8835) (7.2507,0.8836) (7.2742,0.8855) (7.2978,0.8865) (7.3213,0.8886) (7.3449,0.8901) (7.3684,0.8919) (7.3920,0.8929) (7.4155,0.8946) (7.4390,0.8953) (7.4626,0.9049) (7.4861,0.9098) (7.5097,0.9101) (7.5332,0.9103) (7.5567,0.9104) (7.5803,0.9107) (7.6038,0.9120) (7.6274,0.9152) (7.6509,0.9166) (7.6744,0.9206) (7.6980,0.9214) (7.7215,0.9221) (7.7451,0.9254) (7.7686,0.9269) (7.7922,0.9273) (7.8157,0.9286) (7.8392,0.9287) (7.8628,0.9313) (7.8863,0.9323) (7.9099,0.9424) (7.9334,0.9484) (7.9569,0.9484) (7.9805,0.9520) (8.0040,0.9524) (8.0276,0.9530) (8.0511,0.9563) (8.0746,0.9577) (8.0982,0.9586) (8.1217,0.9599) (8.1453,0.9606) (8.1688,0.9610) (8.1924,0.9616) (8.2159,0.9631) (8.2394,0.9646) (8.2630,0.9671) (8.2865,0.9697) (8.3101,0.9733) (8.3336,0.9789) (8.3571,0.9792) (8.3807,0.9801) (8.4042,0.9805) (8.4278,0.9806) (8.4513,0.9849) (8.4748,0.9864) (8.4984,0.9874) (8.5219,0.9880) (8.5455,0.9891) (8.5690,0.9919) (8.5926,1.0025) (8.6161,1.0027) (8.6396,1.0064) (8.6632,1.0076) (8.6867,1.0089) (8.7103,1.0129) (8.7338,1.0262) (8.7573,1.0290) (8.7809,1.0416) (8.8044,1.0423) (8.8280,1.0439) (8.8515,1.0439) (8.8751,1.0479) (8.8986,1.0506) (8.9221,1.0603) (8.9457,1.0609) (8.9692,1.0634) (8.9928,1.0666) (9.0163,1.0669) (9.0398,1.0673) (9.0634,1.0686) (9.0869,1.0701) (9.1105,1.0712) (9.1340,1.0728) (9.1575,1.0872) (9.1811,1.0960) (9.2046,1.0983) (9.2282,1.0983) (9.2517,1.0994) (9.2753,1.1038) (9.2988,1.1040) (9.3223,1.1043) (9.3459,1.1114) (9.3694,1.1201) (9.3930,1.1203) (9.4165,1.1214) (9.4400,1.1257) (9.4636,1.1327) (9.4871,1.1346) (9.5107,1.1368) (9.5342,1.1391) (9.5577,1.1419) (9.5813,1.1425) (9.6048,1.1441) (9.6284,1.1450) (9.6519,1.1453) (9.6755,1.1510) (9.6990,1.1532) (9.7225,1.1657) (9.7461,1.1701) (9.7696,1.1740) (9.7932,1.1781) (9.8167,1.1783) (9.8402,1.1787) (9.8638,1.1793) (9.8873,1.1829) (9.9109,1.1835) (9.9344,1.1852) (9.9579,1.1955) (9.9815,1.1956) (10.0050,1.1958) (10.0286,1.1964) (10.0521,1.1965) (10.0757,1.2100) (10.0992,1.2106) (10.1227,1.2183) (10.1463,1.2225) (10.1698,1.2246) (10.1934,1.2256) (10.2169,1.2308) (10.2404,1.2330) (10.2640,1.2350) (10.2875,1.2444) (10.3111,1.2453) (10.3346,1.2572) (10.3581,1.2597) (10.3817,1.2616) (10.4052,1.2634) (10.4288,1.2646) (10.4523,1.2710) (10.4759,1.2710) (10.4994,1.2711) (10.5229,1.2723) (10.5465,1.2747) (10.5700,1.2759) (10.5936,1.2854) (10.6171,1.2938) (10.6406,1.3119) (10.6642,1.3132) (10.6877,1.3137) (10.7113,1.3146) (10.7348,1.3173) (10.7584,1.3206) (10.7819,1.3313) (10.8054,1.3332) (10.8290,1.3332) (10.8525,1.3532) (10.8761,1.3605) (10.8996,1.3749) (10.9231,1.3755) (10.9467,1.3762) (10.9702,1.3929) (10.9938,1.3980) (11.0173,1.4081) (11.0408,1.4167) (11.0644,1.4446) (11.0879,1.4613) (11.1115,1.4908) (11.1350,1.5024) (11.1586,1.5381) (11.1821,1.5401) (11.2056,1.5544) (11.2292,1.5563) (11.2527,1.5596) (11.2763,1.6063) (11.2998,1.6132) (11.3233,1.6148) (11.3469,1.6380) (11.3704,1.6517) (11.3940,1.6602) (11.4175,1.6790) (11.4410,1.7013) (11.4646,1.7197) (11.4881,1.7253) (11.5117,1.8359) (11.5352,1.8642) (11.5588,1.8996) (11.5823,1.9786) (11.6058,2.0807) (11.6294,2.1739) (11.6529,2.2953) (11.6765,2.4290) (11.7000,2.4643)};
\draw[selected] (.40,3.540)--(1.24,3.540) node[right,text=Ink] {Selected};
\draw[compact] plot coordinates {(0.0000,-0.0053) (0.0235,0.0096) (0.0471,0.0110) (0.0706,0.0216) (0.0942,0.0310) (0.1177,0.0425) (0.1412,0.0472) (0.1648,0.0770) (0.1883,0.0781) (0.2119,0.0843) (0.2354,0.0864) (0.2590,0.0877) (0.2825,0.0913) (0.3060,0.0941) (0.3296,0.0991) (0.3531,0.1007) (0.3767,0.1066) (0.4002,0.1074) (0.4237,0.1082) (0.4473,0.1126) (0.4708,0.1173) (0.4944,0.1196) (0.5179,0.1221) (0.5414,0.1264) (0.5650,0.1287) (0.5885,0.1296) (0.6121,0.1301) (0.6356,0.1339) (0.6592,0.1414) (0.6827,0.1426) (0.7062,0.1431) (0.7298,0.1434) (0.7533,0.1534) (0.7769,0.1552) (0.8004,0.1560) (0.8239,0.1613) (0.8475,0.1620) (0.8710,0.1629) (0.8946,0.1672) (0.9181,0.1675) (0.9416,0.1683) (0.9652,0.1727) (0.9887,0.1771) (1.0123,0.1827) (1.0358,0.1867) (1.0594,0.1870) (1.0829,0.1890) (1.1064,0.1898) (1.1300,0.1902) (1.1535,0.1936) (1.1771,0.1946) (1.2006,0.1957) (1.2241,0.1969) (1.2477,0.1971) (1.2712,0.1973) (1.2948,0.1984) (1.3183,0.1986) (1.3419,0.1987) (1.3654,0.2049) (1.3889,0.2095) (1.4125,0.2166) (1.4360,0.2214) (1.4596,0.2217) (1.4831,0.2227) (1.5066,0.2250) (1.5302,0.2261) (1.5537,0.2272) (1.5773,0.2286) (1.6008,0.2349) (1.6243,0.2373) (1.6479,0.2404) (1.6714,0.2411) (1.6950,0.2457) (1.7185,0.2459) (1.7421,0.2469) (1.7656,0.2472) (1.7891,0.2472) (1.8127,0.2474) (1.8362,0.2497) (1.8598,0.2540) (1.8833,0.2562) (1.9068,0.2611) (1.9304,0.2621) (1.9539,0.2627) (1.9775,0.2642) (2.0010,0.2660) (2.0245,0.2668) (2.0481,0.2669) (2.0716,0.2680) (2.0952,0.2685) (2.1187,0.2719) (2.1423,0.2735) (2.1658,0.2741) (2.1893,0.2751) (2.2129,0.2756) (2.2364,0.2769) (2.2600,0.2776) (2.2835,0.2800) (2.3070,0.2805) (2.3306,0.2851) (2.3541,0.2874) (2.3777,0.2911) (2.4012,0.2924) (2.4247,0.2948) (2.4483,0.2975) (2.4718,0.2979) (2.4954,0.2984) (2.5189,0.3012) (2.5425,0.3028) (2.5660,0.3057) (2.5895,0.3071) (2.6131,0.3127) (2.6366,0.3129) (2.6602,0.3159) (2.6837,0.3194) (2.7072,0.3211) (2.7308,0.3227) (2.7543,0.3255) (2.7779,0.3270) (2.8014,0.3276) (2.8249,0.3278) (2.8485,0.3293) (2.8720,0.3308) (2.8956,0.3309) (2.9191,0.3320) (2.9427,0.3333) (2.9662,0.3350) (2.9897,0.3366) (3.0133,0.3367) (3.0368,0.3430) (3.0604,0.3448) (3.0839,0.3471) (3.1074,0.3485) (3.1310,0.3498) (3.1545,0.3498) (3.1781,0.3511) (3.2016,0.3518) (3.2252,0.3523) (3.2487,0.3531) (3.2722,0.3569) (3.2958,0.3576) (3.3193,0.3583) (3.3429,0.3592) (3.3664,0.3596) (3.3899,0.3606) (3.4135,0.3607) (3.4370,0.3610) (3.4606,0.3621) (3.4841,0.3627) (3.5076,0.3661) (3.5312,0.3666) (3.5547,0.3683) (3.5783,0.3688) (3.6018,0.3704) (3.6254,0.3709) (3.6489,0.3723) (3.6724,0.3733) (3.6960,0.3802) (3.7195,0.3807) (3.7431,0.3813) (3.7666,0.3814) (3.7901,0.3827) (3.8137,0.3830) (3.8372,0.3836) (3.8608,0.3846) (3.8843,0.3846) (3.9078,0.3851) (3.9314,0.3858) (3.9549,0.3859) (3.9785,0.3869) (4.0020,0.3872) (4.0256,0.3899) (4.0491,0.3954) (4.0726,0.3971) (4.0962,0.3990) (4.1197,0.3992) (4.1433,0.4021) (4.1668,0.4034) (4.1903,0.4048) (4.2139,0.4049) (4.2374,0.4076) (4.2610,0.4093) (4.2845,0.4104) (4.3080,0.4110) (4.3316,0.4129) (4.3551,0.4160) (4.3787,0.4176) (4.4022,0.4214) (4.4258,0.4215) (4.4493,0.4223) (4.4728,0.4225) (4.4964,0.4226) (4.5199,0.4231) (4.5435,0.4235) (4.5670,0.4238) (4.5905,0.4239) (4.6141,0.4244) (4.6376,0.4256) (4.6612,0.4268) (4.6847,0.4274) (4.7082,0.4276) (4.7318,0.4284) (4.7553,0.4294) (4.7789,0.4367) (4.8024,0.4396) (4.8260,0.4400) (4.8495,0.4416) (4.8730,0.4419) (4.8966,0.4463) (4.9201,0.4464) (4.9437,0.4477) (4.9672,0.4480) (4.9907,0.4489) (5.0143,0.4492) (5.0378,0.4521) (5.0614,0.4527) (5.0849,0.4529) (5.1085,0.4570) (5.1320,0.4574) (5.1555,0.4616) (5.1791,0.4631) (5.2026,0.4651) (5.2262,0.4660) (5.2497,0.4668) (5.2732,0.4670) (5.2968,0.4671) (5.3203,0.4677) (5.3439,0.4682) (5.3674,0.4695) (5.3909,0.4741) (5.4145,0.4766) (5.4380,0.4775) (5.4616,0.4807) (5.4851,0.4812) (5.5087,0.4830) (5.5322,0.4830) (5.5557,0.4866) (5.5793,0.4917) (5.6028,0.4929) (5.6264,0.4929) (5.6499,0.4967) (5.6734,0.4978) (5.6970,0.4995) (5.7205,0.5001) (5.7441,0.5023) (5.7676,0.5045) (5.7911,0.5050) (5.8147,0.5050) (5.8382,0.5051) (5.8618,0.5052) (5.8853,0.5062) (5.9089,0.5097) (5.9324,0.5126) (5.9559,0.5128) (5.9795,0.5143) (6.0030,0.5152) (6.0266,0.5156) (6.0501,0.5187) (6.0736,0.5229) (6.0972,0.5274) (6.1207,0.5283) (6.1443,0.5322) (6.1678,0.5324) (6.1913,0.5341) (6.2149,0.5377) (6.2384,0.5422) (6.2620,0.5435) (6.2855,0.5444) (6.3091,0.5465) (6.3326,0.5489) (6.3561,0.5544) (6.3797,0.5557) (6.4032,0.5593) (6.4268,0.5622) (6.4503,0.5624) (6.4738,0.5625) (6.4974,0.5629) (6.5209,0.5636) (6.5445,0.5662) (6.5680,0.5677) (6.5915,0.5681) (6.6151,0.5710) (6.6386,0.5716) (6.6622,0.5721) (6.6857,0.5751) (6.7093,0.5763) (6.7328,0.5773) (6.7563,0.5776) (6.7799,0.5799) (6.8034,0.5802) (6.8270,0.5811) (6.8505,0.5829) (6.8740,0.5837) (6.8976,0.5849) (6.9211,0.5850) (6.9447,0.5856) (6.9682,0.5859) (6.9918,0.5859) (7.0153,0.5865) (7.0388,0.5871) (7.0624,0.5878) (7.0859,0.5888) (7.1095,0.5889) (7.1330,0.5902) (7.1565,0.5922) (7.1801,0.5925) (7.2036,0.5933) (7.2272,0.5937) (7.2507,0.5963) (7.2742,0.5993) (7.2978,0.6007) (7.3213,0.6010) (7.3449,0.6054) (7.3684,0.6065) (7.3920,0.6096) (7.4155,0.6116) (7.4390,0.6119) (7.4626,0.6120) (7.4861,0.6126) (7.5097,0.6157) (7.5332,0.6159) (7.5567,0.6166) (7.5803,0.6203) (7.6038,0.6214) (7.6274,0.6247) (7.6509,0.6250) (7.6744,0.6260) (7.6980,0.6263) (7.7215,0.6289) (7.7451,0.6319) (7.7686,0.6331) (7.7922,0.6355) (7.8157,0.6376) (7.8392,0.6425) (7.8628,0.6432) (7.8863,0.6451) (7.9099,0.6457) (7.9334,0.6463) (7.9569,0.6483) (7.9805,0.6487) (8.0040,0.6518) (8.0276,0.6552) (8.0511,0.6565) (8.0746,0.6587) (8.0982,0.6603) (8.1217,0.6625) (8.1453,0.6634) (8.1688,0.6640) (8.1924,0.6644) (8.2159,0.6650) (8.2394,0.6652) (8.2630,0.6704) (8.2865,0.6734) (8.3101,0.6735) (8.3336,0.6806) (8.3571,0.6817) (8.3807,0.6827) (8.4042,0.6851) (8.4278,0.6855) (8.4513,0.6864) (8.4748,0.6866) (8.4984,0.6873) (8.5219,0.6893) (8.5455,0.6928) (8.5690,0.6930) (8.5926,0.6938) (8.6161,0.6950) (8.6396,0.6973) (8.6632,0.7016) (8.6867,0.7037) (8.7103,0.7087) (8.7338,0.7087) (8.7573,0.7227) (8.7809,0.7239) (8.8044,0.7253) (8.8280,0.7280) (8.8515,0.7311) (8.8751,0.7361) (8.8986,0.7403) (8.9221,0.7424) (8.9457,0.7445) (8.9692,0.7470) (8.9928,0.7473) (9.0163,0.7531) (9.0398,0.7561) (9.0634,0.7579) (9.0869,0.7616) (9.1105,0.7620) (9.1340,0.7626) (9.1575,0.7636) (9.1811,0.7689) (9.2046,0.7786) (9.2282,0.7811) (9.2517,0.7836) (9.2753,0.7857) (9.2988,0.7903) (9.3223,0.7909) (9.3459,0.7912) (9.3694,0.7939) (9.3930,0.7967) (9.4165,0.7987) (9.4400,0.8026) (9.4636,0.8036) (9.4871,0.8127) (9.5107,0.8137) (9.5342,0.8167) (9.5577,0.8181) (9.5813,0.8190) (9.6048,0.8204) (9.6284,0.8210) (9.6519,0.8246) (9.6755,0.8322) (9.6990,0.8328) (9.7225,0.8349) (9.7461,0.8352) (9.7696,0.8432) (9.7932,0.8463) (9.8167,0.8479) (9.8402,0.8490) (9.8638,0.8519) (9.8873,0.8529) (9.9109,0.8537) (9.9344,0.8569) (9.9579,0.8572) (9.9815,0.8667) (10.0050,0.8688) (10.0286,0.8694) (10.0521,0.8713) (10.0757,0.8714) (10.0992,0.8777) (10.1227,0.8808) (10.1463,0.8859) (10.1698,0.8866) (10.1934,0.8906) (10.2169,0.8961) (10.2404,0.8967) (10.2640,0.9034) (10.2875,0.9047) (10.3111,0.9080) (10.3346,0.9092) (10.3581,0.9171) (10.3817,0.9210) (10.4052,0.9259) (10.4288,0.9259) (10.4523,0.9260) (10.4759,0.9290) (10.4994,0.9297) (10.5229,0.9298) (10.5465,0.9305) (10.5700,0.9313) (10.5936,0.9450) (10.6171,0.9471) (10.6406,0.9487) (10.6642,0.9529) (10.6877,0.9602) (10.7113,0.9614) (10.7348,0.9641) (10.7584,0.9727) (10.7819,0.9882) (10.8054,0.9913) (10.8290,0.9919) (10.8525,0.9944) (10.8761,1.0061) (10.8996,1.0071) (10.9231,1.0082) (10.9467,1.0165) (10.9702,1.0271) (10.9938,1.0304) (11.0173,1.0326) (11.0408,1.0430) (11.0644,1.0800) (11.0879,1.1045) (11.1115,1.1171) (11.1350,1.1191) (11.1586,1.1475) (11.1821,1.1557) (11.2056,1.1606) (11.2292,1.1673) (11.2527,1.1776) (11.2763,1.2016) (11.2998,1.2140) (11.3233,1.2194) (11.3469,1.2472) (11.3704,1.2580) (11.3940,1.2634) (11.4175,1.2654) (11.4410,1.2713) (11.4646,1.2980) (11.4881,1.3324) (11.5117,1.3991) (11.5352,1.4626) (11.5588,1.4630) (11.5823,1.5349) (11.6058,1.6041) (11.6294,1.6943) (11.6529,1.8060) (11.6765,1.8954) (11.7000,1.9460)};
\draw[compact] (.40,3.060)--(1.24,3.060) node[right,text=Ink] {Optimal code};
\end{tikzpicture}
\caption{Empirical quantiles of the case lengths, sorted separately for
each encoding. One kbit is 1,000 bits. The archived selection and the
optimal code share every pivot.}
\label{fig:costs}
\end{figure}

The host ran Windows 11 build 26300 on an AMD Ryzen 7 7800X3D with
16 logical CPUs and 31.1\,GiB of addressable physical memory.
The C compiler was Clang 19.1.7 via Zig 0.14.1, using
\lean{-O3 -std=c11 -march=native}. The one-threaded searches ran at
below-normal priority with affinity mask \lean{0x3}. The order was cyclically
rotated across rounds. Other applications were active. The C searches
used under 6\,MB of peak working set per process. Front construction
took 1.691\,s and final selection and emission 0.286\,s, each measured
once. The results in Table~\ref{tab:strategy} measure the reconstruction.
Historical search times were unavailable.

The selected records take 48 cases from slack zero and 450 from slack
one. Their bit count is \(32.19\%\) below greedy. In the original
case format a tree with \(s\) pivots and \(r\) rejections consumes
\(8s+(s-1)+7r+1=9s+7r\) bits. The first savings in
Figure~\ref{fig:costs} therefore reflect changes to the tree.
Table~\ref{tab:recode} separates the effect of changing the code
from that of changing the witness. Both codes shorten all 498 cases
after reselection. The unrestricted optimum initially fares worse with
the old witnesses, then gains more through reselection. Its reduction
from the archived payload is \(17.60\%\), or \(17.58\%\) after charging
the two shared tables once.

\begin{table}[htb]
\centering\small
\caption{Costs on the selected trees. The two middle columns count
case bits, excluding the shared tables. Changes count rejection sites
where the witness differs from the archived one.}
\label{tab:recode}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Code & Old witnesses & Reselected & Changes & Table bits\\
\midrule
Seven-bit limit & \(18\,458\,253\)& \(17\,682\,430\)&\(347\,396\)&2\,112\\
Unrestricted & \(18\,693\,323\)& \(17\,370\,718\)&\(381\,489\)&3\,520\\
\bottomrule
\end{tabular}
\end{table}

Two single runs of the transcoders including incidence measurement
and cross-checks took \(50.105\) and \(43.112\) seconds respectively.
Of these, encoding both witness variants and rendering the optimized
Lean modules took \(1.816\) and \(1.624\) seconds. The programs do
different checks. Their times do not isolate the effect of code length.

\paragraph{Controls for witness selection.}
Applying Huffman coding to the archived label frequencies alone gives
\(18\,273\,347\) bits. Picking a cheapest legal label afterwards reduces
this to \(17\,742\,657\). Starting instead with the frequencies of the
seven-bit solution gives \(17\,416\,185\) and then \(17\,371\,059\).
That last code exchanges precisely the lengths of \(55\) and \(56\),
attaining the second cost in Appendix~\ref{app:prices}.

Does the maximum-cover property depend on the selection of these trees?
We repeated the exchange calculation of Section~\ref{sec:coding} on
each of the other three forests. The greedy order of the labels in
each forest again attains every maximum coverage, with no ties among
maximizers. The two slack forests have optima of \(18\,494\,150\) and
\(17\,411\,966\) bits and use the same lengths as the selected trees.
The greedy \emph{pivot} forest has optimum \(25\,826\,801\) bits.
There label 0 becomes one bit shorter and labels 14 and 20 each one
bit longer. Using the selected lengths costs an extra \(2\,204\) bits.
These three forests share the front, starting rows and local tests
with the selected forest. They do not constitute independent samples
of other design problems.

\subsection{What was checked}
The original front has \(6\,522\) pivots, \(3\,304\) lexicographic
exits, 614 state references and \(5\,791\) local rejections.
Its \(153\,645\) bits bring the original total to \(21\,233\,765\)
bits. Joining the references gives \(767\,428\) state nodes, counting
lexicographic exits but excluding direct rejections. The additional
\(2\,043\,177\) rejections comprise \(523\,406\), \(1\,105\,595\) and
\(414\,176\) witnesses of lengths 4, 6 and 8, respectively. The
payload totals exclude state literals and Lean syntax. The 56 generated
sources occupy \(6\,220\,081\) bytes with LF endings.

The proof uses Lean~4.36.0 \cite{deMouraUllrich2021} and Mathlib
\cite{Mathlib2020} at revision \texttt{fc4f59e577fe}.
The 69-module public import closure has \(9\,063\) physical lines
including blanks and comments. Of these, \(6\,744\) are generated.
The primary library has 85 local modules and \(11\,229\) lines, including
\(1\,312\) supporting lines and \(6\,744\) generated lines from the
author's earlier submission, plus \(3\,173\) lines in new modules.
The main proof needs none of the pricing or enumeration modules.

We tested the modular project with no local proof objects, nine fresh
Git checkouts of the pinned dependencies and an initially empty
Mathlib cache. This procedure downloads \(1\,321\) dependency cache
files. The local driver schedules two compiler processes and requests
one Lean worker per process. A preliminary run of the 82 modules before
the four-set comparison and the associated prefix lemmas took
\(1\,419.2\) seconds, including two axiom audits. The archived logs
distinguish compilation, dependency setup and the external data checks.
The peak sum of working sets may count shared pages twice.
For the final 85-module library the build and 54 axiom reports took
\(1\,191.8\) seconds wall time and \(2\,211.2\) sampled CPU seconds.
The peak sum was \(2.38\)\,GiB. Including setup and ten additional
data checks, the run took \(1\,480.8\) seconds. We document a
failed attempt in which the arithmetic library exhausted memory
under a \(5\,200\)\,MiB job limit. The successful run used a
\(7\,168\)\,MiB limit on committed memory. Across six builds on
this host the baseline public proof exported to the same
\(54\,409\,093\) bytes, independently of changes to the auxiliary
results.

The first-block results have a separate build over six of the core
modules. It took \(446.4\) seconds for all 21 modules and the 19
axiom reports with one worker. All six reader configurations accepted
the \(29\,568\,330\)-byte export. To check the interpretation, a graph
program built the partial links from the triples and recorded path
endpoints. It agreed with every flag test on all \(43\,576\) admissible
labelled rows at \(m=16\). The \(10\,244\,096\) allowed additions in
that count weight the classes by orbit size.

Adding the star product and the finite witnesses for
Theorem~\ref{thm:spectrum} gives a 32-module build. Lean checked
all 28 targets of its separate audit. Five reader configurations
accepted the \(30\,895\,925\)-byte export. Con-leche reported an
allocation failure under the \(3\,400\)\,MiB job limit. This gives
no verdict from that reader.

\subsection{Compiling and replaying complete proofs}
A modular build repeatedly loads dependencies. To compare certificate
choices we also concatenated the sources in dependency order and ran
one Lean process per trial. Each trial included the front, the full
set of cases and both public declarations. The trials in a block use
identical imports and checker definitions. In block A we rotated three
choices across three rounds. In block B all runs include the extra
decoder and the two choices alternate in order between rounds.
Independent builds and trials from the other block
were running on the same machine. We do not pool the two blocks.

\begin{table}[htb]\centering\small
\caption{Compiling complete single-file proofs. Wall and sampled CPU times
are medians in seconds. The range is for wall time. Memory is the largest
peak working set in GiB. Only rows in the same block share a preamble.}
\label{tab:compare}
\begin{tabular}{@{}clrrrrr@{}}
\toprule
Block & Cases & Runs & Wall & Range & CPU & GiB\\
\midrule
A & Greedy pivots & 3 & 900.1 & 882.0--988.5 & 917.6 & 2.59\\
A & Selected & 3 & 546.6 & 540.8--621.0 & 569.3 & 2.31\\
A & Seven-bit limit & 3 & 676.1 & 563.9--686.8 & 668.2 & 2.30\\
\midrule
B & Seven-bit limit & 4 & 644.5 & 596.4--690.4 & 656.6 & 2.28\\
B & Optimal code & 4 & 675.4 & 590.8--703.5 & 683.1 & 2.28\\
\bottomrule
\end{tabular}
\end{table}
\begin{table}[htb]\centering\small
\caption{Successful replays of the two public theorems from one export
per variant. Each entry is a single wall time in seconds. The original
Con-ron run used its default parallelism. The two later runs used one worker.}
\label{tab:readers}
\begin{tabular}{@{}lrrr@{}}
\toprule
Configuration & Original & Seven-bit limit & Optimal code\\
\midrule
Lean & 602.4 & 539.1 & 544.9\\
Lean paranoid & 813.0 & 628.9 & 776.9\\
Nanoda & 614.3 & 709.0 & 621.4\\
Lean4Lean & 913.4 & 828.9 & 903.5\\
Con-ron & 195.7 & 1293.0 & 1407.3\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:compare} shows that the selected trees with the
original encoding compiled fastest in block A. The median fell from
\(900.1\) seconds with greedy pivots to \(546.6\) with selected pivots.
Recoding the latter with a seven-bit limit raised it to \(676.1\).
The smaller action code in block B has a higher median wall time.
In fact the first run in each pair finished faster in all four rounds,
giving two wins to each encoding. The ranges overlap substantially.
Fewer bits do not imply a proportional reduction in kernel work.

We separately exported the dependencies of the two public theorems
and replayed the expressions (Table~\ref{tab:readers}).
The two Lean readers use the same kernel
family in different configurations. Nanoda was given a strict axiom
list. Lean4Lean and Con-ron offer additional implementations.
Con-ron ran in verified mode. The original observation used its
default parallelism, so its elapsed time is not directly comparable
to the two single-worker observations.

The sixth configuration, Con-leche, did not complete the full original
proof. A first attempt was interrupted during high memory use. Two
single-worker retries stopped at memory guards of 3 and 4\,GiB.
These stops give no verdict on the proof. All six configurations
accepted four smaller exports covering 38 auxiliary targets and
distinguished a well-typed control from an ill-typed replacement.
Each complete public replay in the table is a single successful
observation. The timings are descriptive.

\subsection{Trust boundary}\label{sec:trust}
The block-level statement, the translation to the kernel's expressions
and correct type checking are the central obligations. No test of the
writer substitutes for any of them. The baseline export has \(12\,573\)
declarations, including \(7\,641\) theorems. Its only axiom declarations
are \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
They express propositional extensionality, choice and soundness of the
quotient constructor. These agree with the transitive axiom report of
each public theorem. The checks use neither native decision procedures
nor extra axioms that trust the result of generated machine code.
The checker reduces arithmetic on natural numbers in the kernel.

To check the target independently of the search implementations,
we separately compiled a reference file that defines the two expected
propositions. Its only local dependencies are the four modules for
blocks, matchings, cycles and perfection. We compared the bodies of
these definitions and their universe parameters to the exported
theorem types and used Lake's comparison library to check all constants
they reference, recursively. All three exports matched. A control with
order 21 in place of 19 failed the comparison. The two recoded
exports each contain \(12\,587\) declarations, in \(53\,372\,903\)
and \(53\,279\,417\) bytes respectively. All have the same three
axiom declarations.

The C and Python programs and the timing harness lie outside the
logical proof. They can change an experimental conclusion or fail
to produce a proof. They cannot discharge a false branch in a
correctly checked term. The separate price and coverage proofs use
the witnesses computed by the original short-walk predicate. The
fractional relaxation and the asymptotic estimates are ordinary
mathematics. Independent readers reduce exposure to a single kernel
implementation. They share the exported expressions
and the trust placed in the specification. Export does not verify the
correspondence between a mathematical sentence and the definition
chosen by a formalizer.
\section{Scope and conclusions}\label{sec:discussion}

Kaski established the order-19 exclusion by computation. The
author's earlier four-design proof ruled out every canonical table
in its representation. Here we have shown in Lean why that
refutation applies to an arbitrary perfect triple system of order 19. The user
of the theorem needs only a block system and an order equation.
The connection can be inspected independently of the case data.
The separate local criterion explains why a search about a distinguished
block reaches precisely the filtered family counted in
Section~\ref{sec:enumeration}.

There are limits to both kinds of generalization. The criterion and
the counting formulas apply to other exterior sizes, but surviving
seeds need not extend. A 16-bit candidate set and witnesses of lengths
4, 6 and 8 are specific to the present exclusion. The decoder lemma
is generic in its input convention while retaining this particular
combinatorial search. The code bound depends on the archived trees
and a fixed language of short-cycle tests. State-dependent codes,
a larger witness language or a
different pivot policy could yield shorter refutations.

The first exterior block can be tested using only two-step walks in
the three matchings. How do the obstructions interact when several
blocks have been added? A second question concerns the cost of choosing
a pivot. Can a search predict the kernel time for a subtree from the
sizes of its intermediate natural numbers?

\paragraph{Artifact and provenance.}
The Hexagon deposit includes the three single-file refutations,
the modular local results and Python verification scripts in \lean{anc/}.
The public theorem is in \lean{PerfectSTS19.Main}. To check it without
running the search programs, change to \lean{anc/} and run
\lean{python -B scripts/reproduce.py --out tmp/full --jobs 2}
with the pinned toolchain, Git and Python 3.11 or later. The first
run downloads dependencies. See \lean{anc/guide.py} for the additional
checks and source notices. This preprint and its supplements are
distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The baseline is traced to commit
\texttt{a6197383764e} of Goldbach Proofs \cite{Goldbach2026}.

\paragraph{Author contributions and AI assistance.}
Weilin Qi submitted the earlier Lean proof to Goldbach Proofs under
the account \texttt{polarisL1n} \cite{Goldbach2026}. Its commit record
identifies GPT-6 and Codex. For the present study, Qi identified
the independent exclusion as the research target, supplied the
source revision and proposed the deduction combining the two frame
theorems. GPT-6 operating through Codex and four delegated agents
analysed the source, developed the mathematical arguments and Lean
proofs, implemented and ran the experiments, searched the literature,
cross-checked the results and drafted the manuscript. The certificate
generator was reconstructed after inspection of earlier experimental
code. Two further reviews using Gemini Neon XHigh through agy
examined the first-block statements and the symmetry appendix. One
suggested the chorded example, and the other led to a more explicit
tail bound and qualifications on the group argument. These reviews were internal.
AI generated most of the text. At submission, no human had checked
and understood any part of this contribution. The Lean checks and
the independent replays reported above are machine checks.

\appendix
\section{The marked distribution}\label{app:asymptotics}

\subsection{An integral with an exponentially small error}
For \(n\ge1\), put \(H_n=h_{2n}\) and \(p_n=H_n/(2n-1)!!\).
The leading limit \(p_n\sim\pi/(4n)\) follows from Kim and Wormald
\cite[Theorem~4]{KimWormald2001}. In their theorem the two prescribed
matchings have one joint component and no common edge for \(n\ge2\),
so the component bound holds for all sufficiently large \(n\).
The probability of a single Hamiltonian union is
\(2^{n-1}(n-1)!/(2n-1)!!\), obtained by ordering and orienting the fixed
pairs around the cycle up to reversal. Squaring this and using Stirling's
formula gives the stated equivalent.

For the finer terms specialize the recurrence of Bonzom, Chapuy and
Do\l\k{e}ga \cite[Theorem~4.7, Eq.~(31)]{BonzomChapuyDolega2022}
to one white and one black vertex. To see the correspondence, start with
a \(2n\)-gon with alternating corner colours and a distinguished
oriented black corner.
The matching \(C\) pairs sides, with endpoints identified by colour.
Corners of each colour join the sides by one of \(A,B\). Hence the vertex
counts after gluing are the numbers of components of \(A+C\) and \(B+C\).
Reading the single rooted face in the opposite construction recovers the
matching. Both surface types are allowed. The root fixes the order of
the sides. This gives \(H_1=H_2=1,H_3=4\), and for \(n\ge4\)
\begin{align*}
(n+1)H_n={}&-(4n-1)H_{n-1}+(5n^3-16n^2+13n-1)H_{n-2}\\
 &+(10n^3-68n^2+150n-107)H_{n-3}\\
 &-(n-4)(2n-7)^2(n-2)^2H_{n-4},
\end{align*}
omitting the last term at \(n=4\).

Define \(w_n=(2n-1)(p_n+p_{n-1})\) for \(n\ge2\)
and \(d_n=w_n-w_{n-1}\) for \(n\ge3\). Upon substitution,
\[
 (n+1)d_n+d_{n-1}
  =\frac{(n-4)(n-2)^2}{(2n-3)(2n-5)}d_{n-2},\qquad n\ge5 .
\]
This reduction is useful because the new recurrence contracts. Indeed,
\[
 (n-1)(2n-3)(2n-5)-4(n-4)(n-2)^2=(3n-7)(4n-7)>0 ,
\]
so \(2^n|d_n|\) is bounded inductively by the maximum of its first two
values. The leading limit fixes \(w_n\to\pi\), whence
\(w_n=\pi+O(2^{-n})\).

Let \(I_n=\int_0^1 t^{2n}/(1+t^2)\,\dd t\).
Then \(I_n+I_{n-1}=1/(2n-1)\). Since \(p_n,I_n\) tend to zero,
alternating summation of the differences of these two consecutive-sum
formulas gives
\[
 |p_n-\pi I_n|\le\sum_{j>n}\frac{|w_j-\pi|}{2j-1}=O(2^{-n}/n).
\]
Substitution \(t=\exp(-u/m)\) for \(m=2n\) gives
\(I_n=(2m)^{-1}\int_0^\infty \ee^{-u}\sech(u/m)\,\dd u\).
All derivatives of sech of fixed order are bounded on the nonnegative
axis. Taylor expansion with remainder and integration against
\(\ee^{-u}\) therefore give, for every fixed \(L\),
\begin{equation}\label{eq:Euler}
 h_m=\frac{\pi(m-1)!!}{2m}
 \left(\sum_{j=0}^L\frac{E_{2j}}{m^{2j}}+O_L(m^{-2L-2})\right),
\end{equation}
where \(E_j\) are defined by \(\sech x=\sum_j E_j x^j/j!\)
near zero. The first four terms in parentheses are
\(1-m^{-2}+5m^{-4}-61m^{-6}\).

\subsection{A uniform expansion at the scale of the rare obstruction}
Set \(G_m(u,v)=\Phi_m(1+u,1+mv)/h_m\). We prove, uniformly on each
fixed bounded complex bidisc, that
\begin{equation}\label{eq:full}
 G_m(u,v)=\ee^{u+v}
 \left(1+\sum_{j=1}^L P_j(u,v)m^{-j}+O_L(m^{-L-1})\right)
\end{equation}
for rational polynomials \(P_j\) of degree at most \(2j\). The constants
may depend on the bidisc.

Write \(s=k+2\ell,\ a=k+\ell,\ d=2s,\ r=m-d\), and
\(S_r=2rh_r/(\pi(r-1)!!)\). From \eqref{eq:marked}, the coefficient of
\(u^k v^\ell/(k!\ell!)\) for a feasible marked family equals
\begin{equation}\label{eq:product}
 \frac{S_r}{S_m}(1-d/m)^{-2}
 \prod_{i=0}^{a-1}\left(1-\frac{d+i}{m}\right)
 \prod_{i=1}^s\left(1-\frac{2i-1}{m}\right)^{-1}.
\end{equation}
Here \(r\ge m/5\), because the \(r\) intervals each have length at
most five. Equation~\eqref{eq:Euler} bounds \(S_r\) above and away from
zero for large even \(r\). Expression~\eqref{eq:product} is thus
bounded by a constant times \(5^{k+2\ell}\). On bounded bidiscs the
factorial denominators make the tail \(k+\ell>\lfloor\log m\rfloor\)
smaller than any fixed inverse power of \(m\), even with any fixed
polynomial factor in \(k,\ell\).

For the retained terms all placements fit when \(m\) is large. Use
\eqref{eq:Euler} through order \(L\) in \(S_r,S_m\), with arguments
\(x/(1-dx)\) and \(x\), where \(x=1/m\). This costs a uniform
\(O_L(m^{-L-1})\) error. In the resulting rational expression the
coefficient \(B_j(k,\ell)\) of \(x^j\) is a polynomial of degree at
most \(2j\). Indeed the formal logarithm in degree \(i\ge1\) uses power
sums of degree at most \(i+1\), and the contribution of the normalized
series has degree at most \(i\). Exponentiation gives the degree bound.

For completeness, the rational expression stays bounded on the
disc \(|x|\le c_L/(1+k+\ell)^2\) for \(c_L>0\) sufficiently small.
Each of the \(O(1+k+\ell)\) linear factors differs from one by
\(O(c_L/(1+k+\ell))\), and the truncated denominator stays close to
one. The evaluation point lies within half this radius for the
retained terms. Cauchy's estimate bounds the Taylor remainder by
\(O_L((1+k+\ell)^{2L+2}m^{-L-1})\). This error is summable after
division by the two factorials.

Summing the coefficients amounts to replacing every falling power
\((k)_i(\ell)_j\) by \(u^iv^j\) after taking out \(\ee^{u+v}\).
This proves \eqref{eq:full}. For example
\[
 B_1=2d-ad-\tfrac12a(a-1)+s^2,\qquad
 P_1=3u+8v-\tfrac32 u^2-3uv-\tfrac12 v^2 .
\]
To check the next coefficient, the logarithm of \eqref{eq:product}
in degree two is
\[
 B_2-\tfrac12 B_1^2
  =d^2-\tfrac12\sum_{i=0}^{a-1}(d+i)^2
       +\tfrac12\sum_{i=1}^s(2i-1)^2 .
\]
In particular \(P_2(-1,0)=-63/8\).
Setting \(u=-1,v=-1/m\) gives \eqref{eq:N}. Multiplication by
\eqref{eq:Euler} and the class estimate in Theorem~\ref{thm:sym} gives
\eqref{eq:classes}. For the distribution, set \(u=z-1,v=w-1/m\).
Then \(\Ex[z^\tau(mw)^\nu]=\ee^{z-1+w}+O(m^{-1})\) for
\(|z|,|w|\le2\). Cauchy's bounds on the two circles of radius two
give coefficient errors \(O(2^{-i-j}/m)\). Summation proves
\eqref{eq:weighted}, including the stated marginal estimates.
This proves Theorem~\ref{thm:asymptotics} subject to the class estimate.
\section{The symmetry correction}\label{app:symmetry}

We prove Theorem~\ref{thm:sym}. Write \(m=2n\ge4\), so all three
colours in a compatible row are distinct. A vertex permutation
preserving the set of matchings induces an element of the symmetric
group on the three colours. Its action on the entire cycle is determined
by the colour permutation and the image of one vertex. Consequently
\(\card{\Aut}\le6m\). We first count the dominant symmetries, then
bound the exceptional groups.

\subsection{A pairing calculation}
Pair the \(2p\) sides of a labelled polygon uniformly, choosing one of
the two endpoint identifications independently at each pair. Let \(q_p\)
be the probability of a single resulting vertex, and set \(q_0=1\).
The estimate we need is
\begin{equation}\label{eq:polygon}
 q_p=\sqrt{\pi/(8p)}\,(1+O(p^{-1})).
\end{equation}

Here is a short derivation with the normalization explicit. Write
\(a_p(N),b_p(N)\) for the unitary and orthogonal Gaussian moments of
Ledoux \cite[Theorems~1 and 3]{Ledoux2009}. In the real symmetric model
the covariance
\(\Ex X_{ij}X_{kl}=\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}\)
gives the two endpoint choices in each Wick pairing of the factors of
\(\operatorname{Tr}(X^{2p})\). Each resulting vertex contributes a
factor \(N\), so
\[
 q_p=\frac{[N]b_p(N)}{2^p(2p-1)!!}.
\]
The unitary recurrence gives \([N]a_p(N)/(2p-1)!!=1/(p+1)\) for
even \(p\) and zero for odd \(p\). All constant terms vanish. Taking
the linear term in Ledoux's coupled recurrence, with
\(W_p=q_p+q_{p-1}\), now gives \(W_1=3/2\) and, for \(p\ge2\),
\[
 (2p-1)W_p=(2p-2)W_{p-1}+s_p,\qquad
 s_p=\begin{cases}
 3\,2^{-p}/p & p\text{ odd},\\
 -3\,2^{-p}/(p+1)&p\text{ even}.
 \end{cases}
\]
Put \(J_p=(2p-2)!!/(2p-1)!!=\int_0^1(1-y^2)^{p-1}\,\dd y\).
Take the same definition of \(s_p\) at \(p=1\), giving \(s_1=W_1\).
Iteration yields
\(W_p=J_p\sum_{j=1}^p s_j4^{1-j}\binom{2j-2}{j-1}\).
The infinite sum is
\[
 \frac34\int_{-1}^1\frac{1-t}{\sqrt{1-t/2}}\,\dd t=\sqrt2 ,
\]
by uniform convergence of the binomial expansion for \(|t/2|\le1/2\).
Since \(4^{1-j}\binom{2j-2}{j-1}\le1\) and \(|s_j|\le3\cdot2^{-j}\),
we have \(W_p=\sqrt2 J_p+O(2^{-p})\). Now \(0\le q_p\le W_p\to0\), so
\(q_p=\sum_{k\ge0}(-1)^k W_{p+1+k}\).
The errors are absolutely summable. For the integrals, partial sums of
the geometric series with ratio \(-(1-y^2)\) are bounded by one
and converge for \(0<y\le1\). Dominated convergence gives
\[
 q_p=\sqrt2\int_0^1\frac{(1-y^2)^p}{2-y^2}\,\dd y+O(2^{-p}).
\]
Replacing the denominator's reciprocal by \(1/2+O(y^2)\) and using
\(\int_0^1 y^2(1-y^2)^p\,\dd y=J_{p+1}/(2p+3)\) proves
\eqref{eq:polygon} by Stirling's formula.

The leading estimate is also a consequence of a recent preprint
\cite[Theorem~8.1]{Vine2026}. On the \(4p\) side endpoints, join each
side's own endpoints by \(U\), consecutive sides at corners by \(V\),
and the endpoints identified by gluing by \(W\).
Then \(U+V\) is Hamiltonian, \(U+W\) consists of 4-cycles, and the
one-vertex event is Hamiltonicity of \(V+W\). For fixed \(U\) its
stabilizer acts transitively on either family of choices for \(V,W\).
Counting pairs in the reverse order fixes \(W\) and takes \(V\)
uniform conditioned on \(U+V\) Hamiltonian. In the cited estimate
the disjoint fixed pair is \(U,W\). No disjointness of \(V,W\)
is imposed in the sampling. The derivation above uses the
published moment recurrences independently.

\subsection{Reflections interchanging the first two colours}
Consider \(g:i\mapsto-i\) on the fixed \(2n\)-cycle. In an invariant
\(C\) the two fixed vertices \(0,n\) must pair together. Call the
\(t=n-1\) two-element orbits \emph{sites}. Either a site is paired
internally or it is paired with another site by one of two bijections.
With \(s\) internal sites and \(s+2p=t\) there are \(t!/(s!p!)\)
possibilities. Their total satisfies
\begin{equation}\label{eq:involutions}
 I(t)=t![z^t]\exp(z+z^2)
 \sim \frac{\ee^{-1/8}}{\sqrt2}(2t/\ee)^{t/2}\exp(\sqrt{t/2}).
\end{equation}

For a direct estimate let \(x=\sqrt{t/2}\), and let \(U,V\) be
independent Poisson variables of means \(x,x^2\), respectively.
Then
\[
 I(t)=t!\,\ee^{x+x^2}x^{-t}\pr(U+2V=t).
\]
For \(|h|\le1\) we have
\(\log\Ex\ee^{h(U-x)}=x(\ee^h-1-h)\le xh^2\).
Applying Markov's inequality at \(h=\pm x^{-1/3}/2\) gives
\[
 \pr\bigl(|U-x|\ge x^{2/3}\bigr)\le2\exp(-x^{1/3}/4).
\]
The required parity of \(U\) has probability \(1/2+o(1)\), since
\(\Ex[(-1)^U]=\ee^{-2x}\). In this window, for the required parity,
\((t-U)/2=x^2-x/2+O(x^{2/3})\). Stirling's formula gives the point
probability for \(V\) there as
\((1+o(1))\ee^{-1/8}/\sqrt{\pi t}\) uniformly. Substitution proves
\eqref{eq:involutions}. In the count \(I(t)\), the distribution
of \(s\) is the law of \(U\) conditional on \(U+2V=t\).
Dividing the displayed tail bound by \(\pr(U+2V=t)=\Theta(t^{-1/2})\)
shows that the relative tail is \(o(t^{-D})\) for every fixed \(D>0\).
This remains negligible when the central summands are weighted by
a probability of order \(t^{-1/2}\).

With every site internally paired, \(A+C\) is a single cycle. Between
each two consecutive orbits along \(0,1,\ldots,n\) there is exactly one
\(A\)-edge, as the reflection swaps \(A,B\). The internal edges join
them into a path and \(0n\) closes it. Remove the internal edges at
\(2p\) specified sites. The resulting paths pair the exposed endpoints
in a cyclic order of sites. Contracting the paths gives exactly the
corners of the polygon model. Thus a uniform pairing of those sites
with random endpoint choices yields a Hamiltonian \(A+C\) with
probability \(q_p\). Reflection then gives Hamiltonicity of \(B+C\).
The number of fixed compatible rows is
\begin{equation}\label{eq:R}
 R_n=\sum_{s+2p=n-1}\frac{(n-1)!}{s!\,p!}q_p
 \sim\frac{\sqrt\pi}{2\sqrt{n-1}}I(n-1).
\end{equation}
The estimate follows from \eqref{eq:polygon} uniformly in the central
window above. In particular \(R_{n-j}/R_n\sim(2n)^{-j/2}\) for fixed \(j\).
If \(n\) is odd, the half-turn also swaps \(A,B\), now with \(n\) sites
and no fixed vertices. The projection of the \(A\)-edges goes once
around the quotient cycle. At each site the two incident projected
edges use different vertices, since \(A\) is a matching. Alternating
them with the internal edges therefore gives one cycle visiting
both vertices at every site. The same construction gives \(R_{n+1}\)
fixed rows.

\subsection{Survival under the reflection}
Let \(n\ge4\). Mark whole reflection orbits of the intervals in
Theorem~\ref{thm:marked}, whose proof gives disjointness. The chord
\(0n\) has length \(n\), whereas each noncentral vertex in a marked
interval has a chord of length two or three. Thus an interval
containing a fixed vertex is centred there. Other intervals occur in
pairs, one in each open half.

Reversal preserves both prescriptions. Contracting a fixed interval
or a reflected pair shortens the two open halves equally. The resulting
cycle still alternates, with a reflection interchanging the colours
and with two opposite fixed vertices. Either starting colour gives
the same count. The free chord of each contracted interval attaches
to its centre on expansion, even if its other end is another such
centre. Hence the bijection of Theorem~\ref{thm:marked} restricts to
the fixed rows. The artifact gives the full fixed-row polynomials.

Let \(Y\) count two-element orbits of triangles, in a uniform
reflection-fixed compatible row. Choose \(j\) disjoint intervals of
length three on a line of \(n-1\) positions on one side, and mark their
images on the other. For fixed \(j\ge1\) and \(n\ge3j+1\),
contraction gives
\[
 \Ex\binom{Y}{j}=\binom{n-1-2j}{j}\frac{R_{n-2j}}{R_n}
       \longrightarrow \frac{(1/2)^j}{j!}.
\]
The alternating inclusion--exclusion bounds at fixed even and odd orders
give \(\pr(Y=0)\to\ee^{-1/2}\). The expected number of fixed triangles is
\(2R_{n-1}/R_n\). There are two positions for a fixed twin
pattern and \(n-5\) for a paired twin orbit on one side. The union
bound therefore gives, for \(n\ge6\),
\[
 0\le \pr(Y=0)-\pr(\text{admissible})
 \le\frac{2R_{n-1}+2R_{n-2}+(n-5)R_{n-4}}{R_n}=o(1).
\]
Thus the admissible fraction of the fixed rows tends to \(\ee^{-1/2}\).

\subsection{Controlling all other colour actions}
We use the averaging argument of Proposition~\ref{prop:orbits}.
There are \((m-1)!\) ordered Hamiltonian matching pairs on labelled
vertices. Starting at vertex zero with the first colour prescribed,
one may order all remaining vertices arbitrarily. Thus counts
invariant under vertex relabelling can be obtained in our fixed
coordinates by dividing the all-labelled count by \((m-1)!\).

A nonidentity permutation fixing every colour acts dihedrally on
\(A+B\). A rotation of order \(d\ge3\) has \(t=m/d\) orbits.
An internally matched orbit allows at most the antipodal pairing.
Two orbits can pair equivariantly in \(d\) ways. Choosing the internally
matched orbits first leaves \(2p\le t\) orbits with at most
\((2p-1)!!\,d^p\le(dt)^{t/2}\) pairings. There are at most \(2^t\)
choices of the internal subset.
Summed over rotations, this is at most
\(\exp((m/6)\log m+O(m))\).
A colour-preserving symmetry fixing a vertex fixes the whole alternating
cycle pointwise. Thus a nonidentity involution preserving all colours has
\(n\) two-point orbits. Its action on the Hamilton
cycle \(A+C\) is a half-turn or a reflection through two edges.
Hence at most two sites can be internally paired in \(C\).
The sum of \(n!/(s!p!)\) over \(s+2p=n\), \(s\le2\), is
\((1+n/4)n!/(n/2)!\) for even \(n\), and \(n!/((n-1)/2)!\) for
odd \(n\). By Stirling and \eqref{eq:involutions}, even after
summing over the dihedral choices there are at most
\(I(n)\exp(-\sqrt{n/2}+O(\log n))\) such rows.

If the colours are cycled and the cube of the permutation is nontrivial,
the preceding bound applies to its cube. For permutations of order
three there are at most \(2^m m^{2m/3}\) choices. Indeed, on a chosen
support of size \(3b\) one has \((3b)!/(3^b b!)\le m^{2b}\).
In the all-labelled model the choice of the first matching then forces
the other two, taking the inverse permutation if necessary. Dividing by
the number of ordered Hamiltonian pairs leaves at most
\[
 2^m m^{2m/3}(m-1)!!/(m-1)!
     =\exp((m/6)\log m+O(m))
\]
rows in the fixed coordinates.

Let \(E\) consist of all rows with a nontrivial kernel on colours
or an element inducing a 3-cycle. This includes groups of order two
that fix all colours. Since \(\log I(n)=(m/4)\log m+O(m)\), the
preceding bounds give \(6m\card E=o(I(n)/n^D)\) for every fixed \(D\).
Outside \(E\) the group embeds in \(S_3\) and contains no 3-cycle,
so a nontrivial symmetry is a unique involution transposing two colours.

For the swap of \(A,B\), the \(n\) reflections \(i\mapsto 2k-i\)
are conjugate by rotations preserving \(\{A,B\}\). Let \(\alpha_n\)
be one for compatible rows and the fraction surviving a specified
reflection's local tests for admissible rows. Write \(S\) for the
number of rows of the chosen kind outside \(E\) with this swap.
Their reflection classes are disjoint outside \(E\), so
\[
 n\alpha_n R_n-6m\card E \le S
 \le n\alpha_n R_n+\mathbf{1}_{n\ {\rm odd}}R_{n+1}.
\]
By \eqref{eq:involutions}--\eqref{eq:R},
\(I(n)/I(n-1)\sim\sqrt{2n}\),
\(nR_n\sim\sqrt{\pi/8}\,I(n)\) and \(R_{n+1}=o(nR_n)\).
The three transposition counts agree by the all-labelled argument.
For \(\alpha=\lim\alpha_n=1\) or \(\ee^{-1/2}\) respectively,
the count of symmetric rows is therefore asymptotic to
\[
 3n\alpha R_n\ \sim\
 \frac{3\sqrt\pi}{4}\,\alpha\ee^{-1/8}
       (m/\ee)^{m/4}\exp(\sqrt m/2).
\]
Dividing by \(h_m\) or \(N_m\), using \eqref{eq:Euler},
\eqref{eq:N} and Stirling's formula, gives the two constants in
Theorem~\ref{thm:sym}. Finally \(6m\,a_m/N_m\) is the mean order of
the automorphism group under row sampling. Outside \(E\) the order
minus one is the indicator of a nontrivial symmetry. Hence
\[
 0\le 6m\,a_m/N_m-1-P_N\le 6m\card E/N_m=o(P_N).
\]
\section{A lower bound from a small set of counts}\label{app:prices}

The proof in Section~\ref{sec:coding} uses 57 maximum-cover problems.
A second proof uses simple marginal counts. In the unrestricted
case only four sets of labels remain to compare. We show
that changing \emph{any} assigned length costs at least 341 bits.
We give the details because the bound must hold even for codes
with arbitrarily long words.

\subsection{Charging for a short word}
Let \(R=2\,037\,386\), and let \(m_w\) count sites whose only legal
label is \(w\). For \(1\le j\le 7\) put
\(D_j=\{w:\ell_w\le j\}\) and \(p_j=3\,600\cdot 2^{9-j}\).
We use inequalities of the form
\begin{equation}\label{eq:band}
 C(D)-p_j\card D\le K_j-341\,\mathbf 1_{\{D\ne B_j\}} .
\end{equation}
The maximizing sets \(B_j\) for \(j=1,\ldots,7\) are
\(\varnothing,\varnothing,\varnothing,G,H,H,T\), in that order.
Recall the three sets from Section~\ref{sec:coding}. Their coverages
are \(1\,191\,128\), \(1\,415\,240\) and \(1\,724\,682\).

For a label \(w\notin U\) its marginal at \(U\) is
\(a_w(U)=C(U\cup\{w\})-C(U)\). This counts sites admitting \(w\)
and missed by \(U\), so it decreases under inclusion of \(U\).
Suppose the possible sets lie between \(L\) and \(V\) under inclusion.
Two reductions preserve a gap of at least \(g\) in the priced objective.
\begin{enumerate}
\item If \(w\in V\setminus L\) and \(a_w(L)+g\le p\), remove \(w\)
from \(V\). Every discarded set improves by at least \(g\) upon
deleting \(w\).
\item If \(w\in V\setminus L\) and \(a_w(V\setminus\{w\})\ge p+g\),
add \(w\) to \(L\). Every discarded set improves by at least \(g\)
upon inserting \(w\).
\end{enumerate}
Each step preserves the optimum. A set discarded at any step
falls short of that optimum by at least \(g\).

Take \(g=341\). For \(j\le3\) the price is at least \(230\,400\)
and the largest total incidence of any label is \(198\,363\).
Only the empty set remains. For \(j=4\) the price is \(115\,200\).
All labels outside \(H\) have total incidence at most \(51\,445\).
Discard them. Put \(F=\{16,17,18,35,36,37\}\). Each member of \(F\)
is the only option in \(H\) on at least \(157\,815\) sites, so all
six are required. Now \(a_{54}(F)=112\,176\) eliminates label 54.
Table~\ref{tab:bands} compares the four remaining possibilities.
The difference between its two largest scores explains the value 341.

\begin{table}[htb]
\centering\small
\caption{The residual comparison at price \(115\,200\). The final
column subtracts the price of every label in the entire set.}
\label{tab:bands}
\begin{tabular}{@{}lrrr@{}}
\toprule
Set \(D\)& \(\card D\)& \(C(D)\)& \(C(D)-115\,200\card D\)\\
\midrule
\(F\)&6&\(1\,074\,346\)&\(383\,146\)\\
\(F\cup\{55\}\)&7&\(1\,190\,787\)&\(384\,387\)\\
\(F\cup\{56\}=G\)&7&\(1\,191\,128\)&\(384\,728\)\\
\(F\cup\{55,56\}\)&8&\(1\,305\,869\)&\(384\,269\)\\
\bottomrule
\end{tabular}
\end{table}

For \(j=5,6\) the prices are \(57\,600\) and \(28\,800\).
Every member of \(H\) is the only option on at least \(76\,425\)
sites. Once these nine labels are included, every other marginal
is at most \(21\,612\). Thus \(H\) alone maximizes the score, giving
\(K_5=896\,840\) and \(K_6=1\,156\,040\).

For \(j=7\) start at \(T\) and price a label at \(14\,400\).
Each omitted member loses at least \(15\,209\) singleton sites.
Each added label can cover at most \(13\,069\) sites outside the
old coverage. No addition recovers a lost singleton. This proves
\eqref{eq:band} with \(K_7=1\,364\,682\) and even gives \(809\)
in place of \(341\) when \(D\ne T\). Thus
\(\sum_{j=1}^7 K_j=3\,802\,290\).

\subsection{Long words and the capacity bound}
Count whole depth-ten slots occupied by a word of length \(n\).
Write \(q(n)=2^{10-n}\) for \(n\le10\) and \(q(n)=0\) otherwise.
Disjointness of extensions gives
\(q(b)+\sum_w q(\ell_w)\le 1\,024\). Long words are allowed to occupy
zero such slots. The following identity tracks the resulting loss.
\[
 q(n)+r(n)=4+\sum_{j=1}^7 2^{9-j}\mathbf 1_{\{n\le j\}},\qquad
 r(n)=
 \begin{cases}
 0&n\le8,\\
 2&n=9,\\
 3&n=10,\\
 4&n\ge11.
 \end{cases}
\]
Put \(A=\sum_w r(\ell_w)\), and let \(E\) be the total excess
over eight of the actual rejection lengths, ignoring shorter words.
For every \(m\ge3\,700\), checking the four cases gives
\[
 3\,700\,r(n)\le m(n-8)_+ + (7\,400-m)_+ .
\]
All \(m_w\) meet this floor. Only labels \(14,22\) have fewer than
\(7\,400\) singleton sites, with \(7\,046\) and \(7\,073\)
respectively. The excess lengths at singleton sites alone pay for
\(\sum_w m_w(\ell_w-8)_+\). Thus \(3\,700 A\le E+681\).

\subsection{Recovering the exact gap}
Write \(P\) for the sum of the penalties in \eqref{eq:band} at
\(D_1,\ldots,D_7\), using \(809\) at the last level. Put
\[
 X=q(b)+4\cdot57+\sum_{j=1}^7 2^{9-j}\card{D_j}-1\,024 .
\]
The slot identity gives \(X\le A\). At most \(C(D_j)\) sites use a
word of length at most \(j\). If \(L\) denotes the complete cost, then
\begin{align*}
 L &\ge 7(757\,602)+498+8R+757\,104b-\sum_{j=1}^7 C(D_j)+E,\\
 L-17\,370\,718
   &\ge \big(757\,104b+3\,600q(b)-2\,435\,808\big)
       +P+E-3\,600X .
\end{align*}
The last line follows by substituting the seven bounds and collecting
terms. The parenthesis vanishes at \(b=2\) and is at least \(164\,496\)
otherwise. Check \(b=1,2,3\) and use \(4(757\,104)\) for \(b\ge4\).
Since \(E-3\,600X\ge100A-681\), any cost within 340 bits of the
claimed minimum requires \(b=2\).

For this value of \(b\), the integer \(X\) is divisible by four.
If \(\card{D_7}=25\) it is divisible by eight, since
\(256+4\cdot57+4\cdot25-1\,024\) is. There are three possibilities.
\begin{enumerate}
\item If \(X\le0\), then \(E-3\,600X\ge0\).
\item If \(X>0\) and \(\card{D_7}=25\), then \(A\ge8\), so
\(E-3\,600X\ge800-681>0\).
\item If \(X>0\) and \(\card{D_7}\ne25\), then \(A\ge4\) and \(P\ge809\).
Thus \(P+E-3\,600X\ge809+400-681>341\).
\end{enumerate}
In the first two cases any changed threshold set costs at least \(341\)
through \(P\) alone. If every threshold set agrees, \(X=0\) and any
word longer than eight incurs at least \(3\,700\) bits of excess.
This proves the lower bound and separation. Equality follows by
choosing a cheapest witness everywhere in the code of
Section~\ref{sec:coding}. To attain the gap, exchange the words for
\(55\) and \(56\). Only \(D_4\) changes. Its coverage drops from
\(1\,191\,128\) to \(1\,190\,787\), exactly \(341\) sites.

\subsection{The exact gap at depth seven}\label{app:seven}
Now require every word, including descent, to have length at most
seven. Every label uses at least one slot at depth seven. Shortening
a word from \(j+1\) to \(j\) uses \(2^{6-j}\) more. Thus
\[
 \sum_{j=1}^6 2^{6-j}\card{D_j} \le 71-2^{7-b}.
\]
Use a price of \(44\,250\) per slot. This particular integer
separates all competing assignments by the full gap. At \(j\le3\)
the price per label is at least \(354\,000\), so the empty set wins
by more than \(1\,114\) against every other choice.

At \(j=6\), force the members of \(H\) using their \(76\,425\)
singleton lower bound, then discard the other labels using the
\(21\,612\) marginal upper bound. At \(j=5\) we must reverse the
order of the two reductions. The price \(88\,500\) exceeds the
\(51\,445\) upper bound outside \(H\). Once these labels are
discarded, every member of \(H\) is indispensable on at least
\(109\,371\) sites among the choices left. Both reductions
preserve a gap of \(1\,114\). The two maximum scores, in order
of decreasing \(j\), are \(1\,016\,990\) and \(618\,740\).

At \(j=4\), the price \(177\,000\) exceeds the largest frequency
\(134\,498\) outside \(F\). For \(D\subseteq F\) we can recover
\(C(D)\) by summing the frequencies of those intersections
\(S_r\cap F\) that meet \(D\). Table~\ref{tab:cap} gives all 64 scores.
The maximum occurs at \(K=\{16,18,36\}\), the second largest at
\(K'=\{16,18,37\}\). Their coverages are \(566\,712\) and
\(565\,598\), respectively.

\begin{table}[htb]
\centering\small
\caption{Scores \(C(D)-177\,000\card D\) for subsets of \(F\).
Read the bits of \(a\) from low to high for membership of \(16,17,18\),
and the bits of \(b\) for \(35,36,37\). Bold marks the maximum, the
underline the second largest.}
\label{tab:cap}
\setlength{\tabcolsep}{4.7pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\(a\backslash b\) & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
0 & 0 & 10\,135 & 16\,598 & 20\,155 & 13\,043 & 16\,633 & 22\,068 & 19\,591 \\
1 & 21\,363 & 28\,999 & 32\,469 & 33\,656 & 29\,145 & 30\,333 & 32\,917 & 28\,157 \\
2 & 11\,163 & 16\,617 & 25\,345 & 24\,319 & 19\,454 & 18\,540 & 26\,186 & 19\,295 \\
3 & 25\,780 & 28\,842 & 34\,563 & 31\,272 & 28\,973 & 25\,763 & 30\,543 & 21\,473 \\
4 & 14\,503 & 20\,273 & 26\,341 & 25\,671 & 25\,073 & 24\,402 & 29\,452 & 22\,841 \\
5 & 29\,174 & 32\,579 & \textbf{35\,712} & 32\,802 & \underline{34\,598} & 31\,656 & 33\,914 & 25\,147 \\
6 & 18\,645 & 19\,926 & 28\,190 & 23\,126 & 24\,571 & 19\,586 & 26\,779 & 15\,941 \\
7 & 27\,077 & 26\,091 & 31\,411 & 24\,203 & 28\,013 & 20\,854 & 25\,245 & 12\,346 \\
\bottomrule
\end{tabular}
\end{table}

The savings against \(7R\) rejection bits are at most
\[
 1\,671\,442 + 44\,250(71-2^{7-b}).
\]
Changing any maximizing set lowers this bound by at least \(1\,114\).
The descent term \(757\,104b + 44\,250\cdot2^{7-b}\) has minimum
\(2\,930\,208\) at \(b=2\). Its next value is \(2\,979\,312\) at \(b=3\).
Consequently the optimum is \(17\,682\,430\). To attain it, give
\(K\) length four, \(H\setminus K\) length five, and the other
48 labels length seven. These lengths with the descent word fill
all 128 slots. A shortest legal choice at every site realizes each
coverage bound simultaneously. Exchanging the words for 36 and 37
changes only \(D_4\) and costs exactly \(1\,114\) bits.

\paragraph{Formal statements.}
The reduction rules are \lean{Pricing.Interval.drop} and
\lean{fill}. The unrestricted argument uses \lean{Pricing.Short.Ledger}
and its \lean{sharp} theorem. The seven-bit argument uses
\lean{Counted.Small.capped}. Both start from positive word lengths
and prefix freedom, with a free choice of descent word. The capacity
inequality follows from \lean{Pricing.Instantaneous.capacity}.
Appendix~\ref{app:measuring} explains how to discharge the finite
premises and realize the four costs with the bit-level interpreters.
\section{From archived bits to exact code lengths}\label{app:measuring}

The price argument needs only counts, whereas a verification run normally
returns a single bit of information about a complete certificate. We
instrument the original reader and prove that the measurements refer to
the decisions it actually makes. A separate proof transports any legal
choice of witnesses to an accepted word. Both proofs use the original
short-walk predicate.

\subsection{Which sites count?}
Write a case as \((t,m,c)\), with packed table \(t\), mask \(m\) and
stream \(c\). The instrumented reader also returns counts of pivots and
descents, and a list of occurrences \((t,i,j,k)\) at which the checker
accepted a rejection. A pair of nested inductions, first on tree fuel
and then on candidate fuel, proves
\[
 \operatorname{rem}(\operatorname{run}(n,t,m,c))
   =\operatorname{verify}(n,t,m,c).
\]
This is \lean{Counted.run_eq}. It includes failure and zero fuel.
Each occurrence retains the table at that point in the traversal.
We concatenate lists in traversal order and index by position.
Equal table entries in two branches therefore contribute twice.
The label \(w\) is available at this index precisely when
\lean{Sts19.block} returns true on the five arguments \(t,i,j,k,w\).

The input object is a binary tree of 498 records. An internal node
adds the counters and concatenates the two lists. Successful reading
requires remainder one in every record. A separate test verifies the
border bits. These facts give acceptance by the old reader, including
its border condition, and hence the corresponding 498 exclusions.
The identity of the input literals with the earlier source is
independently checkable by comparing the three integers in each record.
The Lean theorem refers to those explicit integers.

\subsection{Checking the marginal counts}
Let \(B=2^{22}\). Write \(M(S)=\sum_{w\in S}B^w\). At a site with
option set \(S\), one mask \(M(S)\) suffices to form six consecutive
blocks of 57 indicator digits. They encode, in order,
\begin{enumerate}
\item the available labels \(S\),
\item \(S\) if \(S\) is a singleton, and the empty set otherwise,
\item the analogous singleton test on \(S\cap H\),
\item for each of \(U=H,T,F\), the set \(S\) if \(S\cap U\) is empty,
and the empty set otherwise.
\end{enumerate}
For example, the digit for \(w\) in the block for \(U=F\) contributes
to \(a_w(F)\). Seven additional digits record intersection with
\(F,F\cup\{55\},G,F\cup\{55,56\},H,T\) and nonemptiness of \(S\).
This gives \(349\) digits. A separate 64-digit number counts the
possible intersections with \(F\) in Table~\ref{tab:cap}.

Each digit receives at most one unit per site. Since \(R<B\), addition
never carries between digits. The Lean proof identifies the selected
digits of an integer sum with the cardinalities in the price argument.
It also checks that the number of nonempty option sets is \(R\).
No computation of the number of \emph{distinct} masks is needed here.
To keep the number of live expressions small, we cut each occurrence
list into contiguous slices and check a proposed sum for each slice
by kernel reduction. The concatenation lemma uses
\(\operatorname{take}_k(x)\mathbin{+\!+}\operatorname{drop}_k(x)=x\).
The last slice is the entire remaining suffix. Thus the slice boundaries
and proposed totals are free choices of the generator.

\subsection{Realizing the charged length}
For a successful segment let \(z\) be its input and \(u\) its unread
suffix. Its length \(d\) satisfies \(\lfloor z/2^d\rfloor=u\).
We strengthen the induction hypothesis to allow \emph{any} prescribed
nonzero suffix in the new stream. If a segment contains \(p\) pivots,
\(a\) descents and the rejection list \(I\), the two lengths are
\[
 d_{\rm old}=8p+a+7\card I,\qquad
 d_{\rm new}=7p+2a+\sum_{r\in I}\ell_{w_r}.
\]
The old reader can inspect either ordering of a pivot pair. We check
that every archived pivot has its larger endpoint first. The guarded
reader agrees with the instrumented one whenever this extra check
succeeds. The 120 valid pairs have distinct indices below 128.

The proof of \lean{Counted.transport} constructs a word for the
second part of a concatenation first. That word is nonzero, because
its prescribed suffix is nonzero. Use it as the suffix for the first
part. Shifting twice adds the lengths, and agreement on the suffix
allows the second part to run. At a rejection, the given witness
passes the original test. At a descent the induction hypothesis
applies to the same extended board. The table lemmas lift from finite
windows to arbitrary continuations because only the low seven or eight
bits determine an action. Swapping two labels changes the witness
returned by the table but leaves the consumed length of each word
unchanged.

With suffix one the shift identity says precisely \(2^d\le z<2^{d+1}\).
Thus the complete word has \(d+1\) bits, including its marker.
The predicate \lean{Counted.Recoded} records acceptance of the old
and new streams on the same boards and adds these exact bit lengths
over the batch. The universal lower bounds concern the fixed traversal.
They make no assertion about an arbitrary accepted word obtained by
changing a pivot, a branch or the decoder's grammar.

\paragraph{Closed results.}
The final Lean module imports all 498 records and supplies the
measurements to the general lemmas. In the namespace \lean{Counted},
\lean{archive_reads} proves acceptance and the three traversal totals.
The theorems \lean{archive_optimum} and \lean{archive_capped} quantify
over every prefix code in their respective models and every legal
choice function on the recorded occurrences. Finally
\lean{archive_words} proves the existence of accepted words on the
same input boards at all four costs of Theorem~\ref{thm:coding}.
These conclusions have no external counting hypotheses.
\section{Checking all prefix sizes}\label{app:coverage}

The 57 labels in the order of Theorem~\ref{thm:nested} are
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{@{}*{19}{r}@{}}
16&36&18&37&17&35&56&55&54&44&47&53&48&38&41&45&39&43&46\\
52&40&42&50&51&49&1&3&33&0&2&31&28&32&29&34&19&27&25\\
30&6&26&5&4&7&15&23&24&8&21&9&10&13&12&20&11&22&14
\end{array}
\]
Hereafter identify labels with their ranks, starting at one. Put
\(A_j=\{r:j\in S_r\}\). Partition the sites into rows \(R_i\)
according to their first eligible rank. Write \(M_{ij}=\card{R_i\cap A_j}\)
and let \(s_i\) count sites for which \(i\) is the sole option.
Thus \(M_{ii}=\card{R_i}\) and \(M_{ij}=0\) for \(j<i\).

\subsection{An upper bound from the rows}
For a proposed prefix \(P=U_k\), choose a set \(D_i\supseteq P\)
for each \(i\in P\). There is no requirement that different rows use
the same set. Define
\[
 L_i=\max\left\{s_i,M_{ii}-\sum_{j\in D_i\setminus\{i\}} M_{ij}\right\},
 \qquad
 H_j=\sum_{i>k} M_{ij}+
       \sum_{\substack{i\le k\\j\notin D_i}} M_{ij}\quad(j>k).
\]
For any set \(U\) of labels,
\begin{equation}\label{eq:rowbound}
 C(U)+\sum_{i\in P\setminus U}L_i
 \ \le\ C(P)+\sum_{j\in U\setminus P}H_j .
\end{equation}
Indeed at least \(L_i\) sites of row \(i\) have no alternative in
\(D_i\), by the union bound and the singleton count. If \(i\) is
omitted, these sites are lost unless recovered by a new label outside
\(D_i\). The second sum in \(H_j\) pays for such recoveries, the
first for all gains on later rows. This proves \eqref{eq:rowbound}.
For general modular upper bounds on submodular functions see
Iyer et al.\ \cite{IyerEtAl2013}.

Use \(D_i=U_{t_i}\). Given a proposed lower bound \(p\), take
\(t_i\) as large as possible with \(t_i\ge k\) and \(L_i\ge p\).
Larger cuts can only decrease \(H_j\). Hence one can try just the
breakpoints of the lower bounds, discarding infeasible choices.
If \(q=\max_{j>k}H_j\le p\), any \(k\)-set loses at least \(p-q\)
per replacement. The following are representative pairs of bounds.
\[
\begin{array}{@{}crrrrrrr@{}}
 k&5&7&9&14&25&46&56\\ \hline
 p&164199&116782&91030&19552&17962&9154&7079\\
 q&164101&116441&21612&19552&13251&9153&7052
\end{array}
\]
The tests give strict separation for \(5\le k\le56\) except at
14. There the cuts are nine copies of 57 followed by
\(34,26,25,21,14\). Only \(L_{14}\) and \(H_{16}\) can meet
the common bound. The exchange really does tie, since
\[
 M_{14,14}=19\,552=42+30+19\,480=M_{14,16}+M_{15,16}+M_{16,16}.
\]
This accounts for the two optima in Theorem~\ref{thm:nested}.

For \(1\le k\le4\), using any label outside the first six covers
at most \((k-1)198\,363+134\,498\) sites, by column sums. The
first six give the following coverages, obtained by adding
\(177\,000k\) to the scores in Table~\ref{tab:cap}.
\[
\begin{array}{@{}lrrrr@{}}
 k&1&2&3&4\\ \hline
 C(U_k)&198363&386469&566712&741914\\
 \text{Best other subset of the six}&193598&383174&565598&740802
\end{array}
\]
The displayed maxima strictly exceed the exterior bound. Sizes zero
and 57 allow no choice.

The Lean proof \lean{Counted.Ranked.Certificate.weighted} works for
arbitrary protection sets. A separate scan uses the arithmetic of
Appendix~\ref{app:measuring} to count the \(58\cdot57\) entries of
the singleton row and the matrix, in radix \(2^{22}\). It tests all
57 labels at each site and records the first hit. This requires
\(2\,650\) slices of at most 850 sites. The checks of the cuts and
the equality case need only the counts. The order and assignment
arguments then apply to the occurrences themselves. For this
version we verified the numerical coverage claims by two Python
calculations, \lean{generator/coverage.py} and
\lean{generator/rank_bound.py}. The deposit includes the matrix, the
bound checks and a generator of the Lean scan. We had yet to complete
the full Lean scan at the time of writing. The Lean exclusion and the separate closed proofs of
the code lengths in Appendix~\ref{app:measuring} do not use it.

\subsection{Where fractional coverage differs}
The upper bound also explains why a linear relaxation nearly suffices.
Consider the standard maximum-coverage relaxation \cite{Steurer2014},
with total selection weight fixed at \(k\),
\[
 \max\sum_r z_r,\qquad
 0\le x_j,z_r\le1,\quad\sum_j x_j=k,\quad
 z_r\le\sum_{j\in S_r}x_j .
\]
The rest of this appendix is an ordinary proof, with exact rational
checks in \lean{generator/rank_lp.py}.

\begin{proposition}
The fractional optimum exceeds the integral optimum only at sizes
three and four, by \(12\,055/2\) and \(1\,774\), respectively.
The optimal selection vector is unique except at size 14, where the
optimal face is the segment joining the two integral solutions.
\end{proposition}
\begin{proof}
Write \(N=2\,037\,386\). For any \(0\le y_r\le1\), take the convex
combination of the two upper bounds on \(z_r\) with weight \(y_r\)
on the incidence bound. With \(b_j=\sum_{r\in A_j}y_r\) this gives
\[
 \sum_r z_r\le N-\sum_r y_r+\sum_j b_jx_j.
\]
For \(5\le k\le56\), take \(y_r=1\) after row \(k\) and at the
sites of row \(i\le k\) with no alternative in \(D_i\). Elsewhere
take zero. The inequality is tight at the prefix, with \(b_i\ge L_i\)
inside it and \(b_j\le H_j\) outside. The same strict comparisons
apply. At 14 only coordinates 14 and 16 can vary and the two known
endpoints attain equality. Convexity gives the entire segment.
Size one follows from the unique largest column sum, and the two
extreme sizes are immediate.

For the remaining sizes, number the 64 bins by the integer mask \(m\)
of eligible ranks among the first six, rank one in the low bit.
Let \(n_m\) be its count. These counts are recoverable from
Table~\ref{tab:cap}. For \(F\) the first six and \(B\subseteq F\),
\(\sum_{m\subseteq B}n_m=N-C(F\setminus B)\), so subtract the
contributions of proper subsets in order of increasing size.
Write \(Y_m\) for the sum of the multipliers in the bin and distribute
it uniformly.
Always \(b_j\le134\,498\) for \(j>6\).

For \(k=2\) start with \(Y_m=n_m\). Use zero if both first ranks
occur or the low four bits represent 13. In bins \(5,9,14\) subtract
\(3\,093,1\,586,31\) respectively from \(n_m\). The first six
coefficients are \(188079,188075,188074,188074,188063,187003\).
The bound is tight at \(U_2\), uniquely maximizing the linear form.

For \(k=3,4\), use \(Y_m=n_m\) if the mask contains fewer than
two ranks, and zero otherwise except for the following pairs.
\[
\begin{array}{@{}c|rrrrrrrrr@{}}
 \{i,j\}&12&24&26&34&35&36&45&46&56\\ \hline
 k=3&595&2500&2413&1000&3000&2127&6799/2&3915/2&6803/2\\
 k=4&0&0&0&127&0&0&1316&1414&2485
\end{array}
\]
Here \(ij\) denotes the pair of ranks \(i,j\). The first six
coefficients are all \(174\,000\) at size three. At size four they
are \(173\,405,168\,492\) followed by four copies of \(168\,000\).
The upper bounds are \(1\,145\,479/2\) and \(743\,688\).
They are attained by six halves, and by two ones followed by four
halves, respectively, with all other weights zero. In both cases take
each \(z_r\) as large as allowed.

Equality forces all exterior weights to vanish, and at size four
the first two weights to equal one. Each positive pair entry lies
strictly below the corresponding bin count. Thus both bounds on its
sites must be tight, giving \(x_i+x_j=1\). On the remaining ranks
these pairs form a connected graph containing the triangle
\(4,5,6\). All its weights must equal one half.
\end{proof}

\begingroup
\small
\raggedright
\setlength{\bibsep}{5pt plus 1pt}

\endgroup
\end{document}